\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage[section]{placeins}
\usepackage{enumitem,booktabs,needspace,array,graphicx}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\skip\footins=6pt plus 4pt minus 2pt
\newcommand{\hidedot}[1]{}%
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathbb D}
\newcommand{\cS}{\mathcal S}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Qrel}{Q_{\mathrm{rel}}}
\newcommand{\T}{\mathsf T}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)}}
\hypersetup{pdftitle={Robinson's (1947) one-half conjecture is true},pdfauthor={Dave Goel},pdfkeywords={univalent functions, Robinson's conjecture, radius of univalence, Grunsky inequalities, computer-assisted proof}}
\title[Robinson's one-half conjecture]{Robinson's (1947) one-half conjecture is true}
\author{Dave Goel}
\email{david44hello@gmail.com}
\subjclass[2020]{Primary 30C45; Secondary 30C55, 65G30}
\keywords{univalent function, radius of univalence, Robinson's conjecture, Grunsky inequalities, interval arithmetic}
\date{}
\newif\iflong \longfalse
\begin{document}
\maketitle
\thispagestyle{empty}
\enlargethispage{24pt}
\begin{center}\vspace{-1.2\baselineskip}\small \href{https://doi.org/10.5281/zenodo.23953160}{November 4, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RMRMZ.UMGKY}{mathpreprints.org/RMRMZ.UMGKY}\end{center}\vspace{0.3\baselineskip}

\begin{abstract}
Let $\cS$ be the class of univalent functions $f(z)=z+a_2z^2+\cdots$ in the unit disc. In 1947 Robinson asked for the largest $r$ such that $\Gamma f=\frac12(f+zf')$ is univalent in $|z|<r$ for every $f\in\cS$. Robinson proved $r\ge0.38$, observed that the Koebe function gives $r\le\frac12$, and conjectured $r=\frac12$. Barnard proved $r\ge0.49$ in 1978. We prove Robinson's conjecture: for every $f\in\cS$, $\Gamma f$ is injective on the closed disc $|z|\le\frac12$. By the argument principle it suffices to show that $Q_f(z,w)=1+(zf'(z)-wf'(w))/(f(z)-f(w))$ does not vanish for distinct $z,w$ with $|z|=|w|=\frac12$; we prove that $\re Q_f>0$ there. For $z$ and $w$ close together we compare the Koebe transform of $f$ at their midpoint with a rotated and dilated Koebe function, using the area theorem and de Branges' theorem. For the other pairs we express $Q_f$ through the Grunsky matrix of the odd square root of $f$ and reduce the problem, by the minimum principle, to inequalities in at most four real variables. Both parts end in finite computations in exact rational or rigorous interval arithmetic.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-11-04, 22:37 UTC} --- v2.00: \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-11-16, 21:39 UTC} --- v3.03: \href{https://doi.org/10.5281/zenodo.23953160}{doi:10.5281/zenodo.23953160} (latest \href{https://doi.org/10.5281/zenodo.23953159}{23953159}) $\cdot$ \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v3.03}{GitHub v3.03}
\item \textbf{2026-11-17, 05:02 UTC} --- v3.04: \href{https://doi.org/10.5281/zenodo.24297234}{doi:10.5281/zenodo.24297234} $\cdot$ \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v3.04}{GitHub v3.04}
\item \textbf{2026-12-21, 00:58 UTC} --- v3.05: \href{https://doi.org/10.5281/zenodo.25467382}{doi:10.5281/zenodo.25467382} $\cdot$ \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v3.05}{GitHub v3.05}
\item \textbf{2026-12-23, 04:21 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25551577}{doi:10.5281/zenodo.25551577} $\cdot$ \href{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v4}{GitHub v4}
\end{itemize}
An expanded version of this paper, with further results, is~\cite{Goel26}, at \url{https://doi.org/10.5281/zenodo.23953148}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_robinson-1947-one-half-conjecture/tree/v3.04/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 117 of 153 checked statements are proved unconditionally (Lemmas~2.1, 2.3, 4.2, 4.3, 4.7, 5.3, 5.4, 7.2, and~8.1, Propositions~2.5 and~5.2, for given Grunsky coefficients Lemmas~3.1 and~6.3 and Proposition~5.1, Corollary~5.5, Remark~5.6, Parts~i and~iv of~Lemma~4.4, Parts~i and~ii of~Lemma~4.5, Part~i of~Proposition~7.5, and single proof steps, among them the last steps of~Propositions~6.1 and~7.1 from bounds of the second group), and 36 (Theorems~1.1 and~1.2, Propositions~2.4, 4.1, 6.1, and~7.1, Lemmas~2.2, 4.6, 7.3, 7.4, and~7.6, the other parts of~Lemmas~4.4 and~4.5 and of~Proposition~7.5, Remark~8.2, and single proof steps) are proved from six cited theorems, namely the argument principle and the Jordan curve theorem, de~Branges' theorem, the area theorem, Grunsky's inequality, and the expansion of functions of two variables into power series, and from fourteen bounds that the programs of this paper enclose, for~Lemmas~4.8, 6.2, 6.4, and~7.6, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Lemmas~4.8, 6.2, and~6.4 are not formalized as stated.}
\section{Introduction}\label{sec:intro}

Let $\cS$ be the class of functions $f(z)=z+a_2z^2+a_3z^3+\cdots$ that are holomorphic and injective (univalent) in the unit disc $\D=\{|z|<1\}$. In a study of univalent majorants, R.~M.~Robinson \cite[Section~2.7]{Rob47} considered the operator
\[
 \Gamma f(z)=\frac{f(z)+zf'(z)}2=\frac12\,\bigl(zf(z)\bigr)' ,
\]
which multiplies the coefficient $a_n$ by $\frac{n+1}2$, and asked for the largest $r$ such that $\Gamma f$ is univalent in $|z|<r$ for every $f\in\cS$. (Robinson writes $H=(zG)'$, which is $2\,\Gamma G$; the factor does not affect univalence.) Robinson proved that $\Gamma f$ is univalent in $|z|\le0.38$ (and even maps this disc onto a star-shaped domain), and observed that no radius larger than $\frac12$ can work: for the Koebe function $k(z)=z/(1-z)^2$ the derivative of $\Gamma k(z)=z/(1-z)^3$ vanishes at $z=-\frac12$. Robinson wrote \cite[p.~18]{Rob47}: ``It appears likely that the sharp radius is $1/2$. For it is easily seen that $|z|<1/2$ is the largest circle in which $H'(z)\ne0$ always holds.'' This is Robinson's one-half conjecture.

Livingston \cite{Liv66} proved that the radius is $\frac12$ for close-to-convex functions, and hence for starlike ones. For the whole class $\cS$ an argument through starlikeness cannot reach $\frac12$: Barnard \cite{Bar75} showed that the radius of starlikeness of $\Gamma(\cS)$ is less than $0.445$, and Pearce \cite{Pea83} showed that it is at least $0.435$. Using the Grunsky inequalities, Barnard \cite{Bar78} proved that $\Gamma f$ is univalent in $|z|<0.49$ for every $f\in\cS$; in Barnard's words, ``the minimum lower bound over the class $\cS$ lies between $.49$ and $.5$'' \cite[p.~135]{Bar78}. We know of no later improvement of $0.49$ for the whole class $\cS$. We prove the conjecture (Table~\ref{tab:new}, Figure~\ref{fig:before-after}).

\begin{theorem}\label{thm:main}
For every $f\in\cS$, the function $\Gamma f$ is injective on the closed disc $|z|\le\frac12$. The radius $\frac12$ is sharp, as Robinson observed \cite[p.~18]{Rob47}.
\end{theorem}

Theorem~\ref{thm:main} follows from a statement about pairs of points on one circle. For $f\in\cS$ and distinct $z,w\in\D$ let
\[
 Q_f(z,w)=1+\frac{zf'(z)-wf'(w)}{f(z)-f(w)},
\]
so that $\Gamma f(z)-\Gamma f(w)=\frac12(f(z)-f(w))\,Q_f(z,w)$; Barnard \cite[(1)]{Bar78} uses the same quotient.

\begin{theorem}\label{thm:circle}
For every $f\in\cS$, every $r\in(0,\frac12]$ and all distinct $z,w$ with $|z|=|w|=r$,
\[
 \re Q_f(z,w)>0 .
\]
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.45\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\toprule
Best result before this paper & New result\\
\midrule
univalent in $|z|\le0.38$, and the radius $\frac12$ cannot be enlarged (Robinson 1947 \cite{Rob47}); univalent in $|z|<0.49$ (Barnard 1978 \cite{Bar78}) & $\Gamma f$ is univalent in $|z|<\frac12$ for every $f\in\cS$, and even injective on $|z|\le\frac12$ (Theorem~\ref{thm:main})\\\addlinespace
$Q_f(z,w)\ne0$ for $|z|=|w|<0.49$ \cite{Bar78} & $\re Q_f(z,w)>0$ for all distinct $z,w$ with \mbox{$|z|=|w|\le\frac12$} (Theorem~\ref{thm:circle})\\
\bottomrule
\end{tabular}
\caption{What was known before, and what this paper proves.}\label{tab:new}
\end{table}

\begin{itemize}[leftmargin=*]
\item Our proof does not use starlikeness; it cannot use $(\Gamma f)'\ne0$ on the circle $|z|=\frac12$, since $(\Gamma k)'(-\frac12)=0$ (Figure~\ref{fig:koebe}).
\item The proof of Theorem~\ref{thm:circle} gives explicit lower bounds for small and for large angles: $\re Q_f(z,w)\ge\sin^2(\theta/2)/80$ when the angle $\theta$ between $z$ and $w$ is at most $2\arcsin\frac{17}{40}\approx50.3^\circ$, and $\re Q_f(z,w)>\frac1{2000}$ when $\theta\ge135^\circ$ (Remark~\ref{rem:quantitative} and Figure~\ref{fig:bounds}).
\end{itemize}

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/figure1.pdf}
\caption{The colour at height $r$ says what is known for the closed disc of radius $r$. Green: $\Gamma f$ is injective on it for every $f\in\cS$. Grey: not known. Red (hatched): not injective for some $f\in\cS$ (the Koebe function, Proposition~\ref{prop:sharp}). (a) Green for $r<0.49$ \cite{Bar78}, grey for $0.49\le r\le\frac12$. (b) Green for all $r\le\frac12$. The angle scale of (b) concerns only the circle $|z|=|w|=\frac12$: three arguments cover the three marked ranges of the angle $\theta$ between two of its points.}\label{fig:before-after}
\end{figure}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}@{}}
\toprule
Part of the proof & Method & Computation\\
\midrule
Reduction to the circle, the formula for $Q_f$ through the Grunsky matrix, reduction to unitary matrices, sharpness (Robinson's observation) & analysis only (Sections~\ref{sec:reduction}, \ref{sec:tools}, \ref{sec:grunskyq}, \ref{sec:proof}) & none\\\addlinespace
$0<\theta\le\theta_0$ & analysis, two polynomial positivity certificates ($72$ and $410$ coefficients), and two explicit inequalities on each of $256$ cells (Section~\ref{sec:near}) & exact rational arithmetic\\\addlinespace
$135^\circ\le\theta\le180^\circ$ & analysis, and finite covers by rational cells (Section~\ref{sec:far}) & exact rational arithmetic\\\addlinespace
$50.3^\circ\le\theta\le135^\circ$ & interval arithmetic on eleven bands of $\theta$, about $3\cdot10^5$ boxes (Section~\ref{sec:middle}) & Arb ball arithmetic\\
\bottomrule
\end{tabular}
\caption{The parts of the proof and the computations they use.}\label{tab:verification}
\end{table}

\subsection*{The idea of the proof}
By the argument principle, a function holomorphic near a closed disc and injective on its boundary circle is injective on the closed disc (Lemma~\ref{lem:circle}). So it suffices to show $Q_f(z,w)\ne0$ for distinct $z,w$ on the circle $|z|=\frac12$, and after a rotation of $f$ we may take $z=\frac12e^{i\theta/2}$ and $w=\bar z$ with $0<\theta\le\pi$ (Section~\ref{sec:reduction}). We show $\re Q_f(z,w)>0$, in three ranges of $\theta$.

For $0<\theta\le\theta_0=2\arcsin\frac{17}{40}$ (Section~\ref{sec:near}) we move the midpoint of the pair to the origin by a disc automorphism, compare the resulting function with the rotated and dilated Koebe function $u\mapsto k(cu)/c$, $|c|\le1$, that has the same second coefficient, and bound the difference through the area theorem and de Branges' coefficient theorem. This gives $\re Q_f\ge\sin^2(\theta/2)/80$. The proof uses two polynomial positivity certificates and two explicit inequalities on each of $256$ cells, all checked in exact rational arithmetic.

For the larger angles we use the Grunsky matrix of the odd square root $h(s)=\sqrt{f(s^2)}$. In Section~\ref{sec:grunskyq} we show that $Q_f(z,w)$ is an explicit entire function $\Qrel$ of the $2\times2$ compression $O_2$ of the odd block of this matrix, and the strong Grunsky inequality says $\|O_2\|\le1$. By Takagi's factorization and the minimum principle, $\re\Qrel$ is smallest at a symmetric unitary matrix, which leaves three real parameters. For $135^\circ\le\theta\le180^\circ$ (Section~\ref{sec:far}) explicit estimates of $zf'(z)/f(z)+wf'(w)/f(w)$ and of the rest of $Q_f$ give $\re Q_f>\frac1{2000}$. For $50.3^\circ\le\theta\le135^\circ$ (Section~\ref{sec:middle}) we prove positivity of an explicit function of four real variables by rigorous interval arithmetic: of $\re\Qrel$ itself for $\theta\ge90^\circ$, and, below $90^\circ$, of $\re\Qrel$ plus a correction controlled by the even block of the Grunsky matrix. Wikstr\"om \cite{Wik26} also combines a compression of the Grunsky matrix with interval arithmetic, for the univalent Bloch--Landau constant. Lemma~\ref{lem:connector} shows $\theta_0>50.3^\circ$, so the three ranges cover all angles (Section~\ref{sec:proof}). Table~\ref{tab:verification} lists the parts of the proof and the computations they use.

Barnard's proof \cite{Bar78} splits $Q_f$ into $p(z)+p(w)$, where $p=zf'/f$, and a remainder controlled by the Grunsky inequalities. It bounds the two parts separately, with bounds that depend only on the common modulus $|z|=|w|$. We use this split as the main estimate only for large angles (Section~\ref{sec:far}), and there we bound $p(z)+p(w)$ as one quantity, through the odd square root, not term by term.

Section~\ref{sec:tools} collects the classical tools, and Section~\ref{sec:proof} assembles the proof. \iflong Appendices~A--C give the formulas and data behind the computations for the three ranges; Appendix~D treats the Koebe function in the matrix picture and lists open questions.\fi

\section{Reduction to pairs of points on the circle \texorpdfstring{$|z|=\tfrac12$}{|z|=1/2}}\label{sec:reduction}

Throughout, $\D_r=\{z:|z|<r\}$ and $\overline{\D}_r=\{z:|z|\le r\}$, and $\D=\D_1$. For $f\in\cS$ and distinct points $z,w\in\D$ we have $f(z)\ne f(w)$, and we put
\begin{equation}\label{eq:Q}
 Q_f(z,w)=1+\frac{zf'(z)-wf'(w)}{f(z)-f(w)} .
\end{equation}
The quotient $Q_f$ is symmetric in $z$ and $w$.

\begin{lemma}\label{lem:identity}
For $f\in\cS$ and distinct $z,w\in\D$,
\[
 \Gamma f(z)-\Gamma f(w)=\tfrac12\bigl(f(z)-f(w)\bigr)\,Q_f(z,w).
\]
In particular $\Gamma f(z)=\Gamma f(w)$ if and only if $Q_f(z,w)=0$.
\end{lemma}

\begin{proof}
By definition $2\bigl(\Gamma f(z)-\Gamma f(w)\bigr)=\bigl(f(z)-f(w)\bigr)+\bigl(zf'(z)-wf'(w)\bigr)$. Divide by $f(z)-f(w)$, which is not $0$ because $f$ is injective.
\end{proof}

The next lemma replaces the whole closed disc $\overline{\D}_{1/2}$ by its boundary circle. It is the classical fact, sometimes called Darboux's theorem and proved by the argument principle, that a function holomorphic near a closed disc and injective on its boundary circle is injective on the closed disc; for completeness we give the proof.

\begin{lemma}\label{lem:circle}
Let $\rho>0$, and let $G$ be holomorphic on a neighbourhood of $\overline{\D}_\rho$. If $G$ is injective on the circle $|z|=\rho$, then $G$ is injective on $\overline{\D}_\rho$.
\end{lemma}

\begin{proof}
The restriction of $G$ to the circle is continuous and injective, so its image $J$ is a Jordan curve. By the Jordan curve theorem \cite[Corollaries~1.4 and~1.6]{HS18}, $\C\setminus J$ has exactly two components, a bounded one $\Omega$ and an unbounded one $\Omega'$, and $J$ is the boundary of each. For $c\notin J$ let $N(c)$ be the number of zeros of $G-c$ in $\D_\rho$, counted with multiplicity. Since $G-c$ has no zero on the circle, the argument principle \cite[Chapter~4, Section~5.2]{Ahl79} gives $N(c)=\operatorname{ind}_J(c)$, the winding number of $J$ about $c$. The winding number is $0$ on $\Omega'$ and constant on $\Omega$ \cite[Chapter~4, Section~2.1]{Ahl79}, and its value on $\Omega$ is $1$ or $-1$ \cite[Theorem~3.2]{HS18}.

First, $G(\D_\rho)\subset\Omega$. Suppose instead that $G(z_1)\in J\cup\Omega'$ for some $z_1\in\D_\rho$. The function $G$ is not constant, so by the open mapping theorem $G(\D_\rho)$ is an open set containing $G(z_1)$. Every neighbourhood of a point of $J\cup\Omega'$ meets $\Omega'$, because $J$ is the boundary of $\Omega'$. Hence some $c'\in\Omega'$ has a preimage in $\D_\rho$, so $N(c')\ge1$, while $\operatorname{ind}_J(c')=0$, a contradiction.

Consequently every $c\in G(\D_\rho)$ lies in $\Omega$ and has $N(c)\ge1$, so the winding number is $1$ on $\Omega$ and $N(c)=1$ for every $c\in\Omega$: each value in $\Omega$ is taken exactly once in $\D_\rho$, and with multiplicity one. Thus $G$ is injective on $\D_\rho$. It is injective on the circle by hypothesis, and $G(\D_\rho)\subset\Omega$ is disjoint from $J=G(\{|z|=\rho\})$. Hence $G$ is injective on $\overline{\D}_\rho$.
\end{proof}

Barnard reduces the problem to pairs with $|z|=|w|$ by the minimum principle \cite[p.~136]{Bar78}; Lemma~\ref{lem:circle} goes one step further and reduces it to pairs on the single circle $|z|=\tfrac12$. Two symmetries then fix the position of such a pair.

\begin{lemma}\label{lem:normalize}
Let $f\in\cS$ and let $\phi$ be real. The rotation $f_\phi(z)=e^{-i\phi}f(e^{i\phi}z)$ belongs to $\cS$, and $Q_{f_\phi}(z,w)=Q_f(e^{i\phi}z,e^{i\phi}w)$. For $0<r\le\frac12$ the dilation $F(u)=f(2ru)/(2r)$ belongs to $\cS$, and $Q_F(z,w)=Q_f(2rz,2rw)$.
\end{lemma}

\begin{proof}
Both $f_\phi$ and $F$ are holomorphic and injective on $\D$ (for $F$ because $|2ru|<1$ when $|u|<1$), vanish at $0$ and have derivative $1$ there. For the rotation, $zf_\phi'(z)=e^{-i\phi}\,(e^{i\phi}z)\,f'(e^{i\phi}z)$, and the factor $e^{-i\phi}$ cancels between the numerator and the denominator of \eqref{eq:Q}. For the dilation, $zF'(z)=(2rz)f'(2rz)/(2r)$, and the factor $1/(2r)$ cancels in the same way.
\end{proof}

Two distinct points on the circle $|z|=\frac12$ have an angular distance $\theta\in(0,\pi]$; after naming them suitably they are $z=\frac12e^{i(\phi+\theta/2)}$ and $w=\frac12e^{i(\phi-\theta/2)}$ for some real $\phi$. By Lemma~\ref{lem:normalize}, $Q_f(z,w)=Q_{f_\phi}(z_\theta,\overline{z_\theta})$ with
\begin{equation}\label{eq:ztheta}
 z_\theta=\tfrac12e^{i\theta/2},\qquad 0<\theta\le\pi .
\end{equation}
So the values of $Q_f$ on pairs of distinct points of the circle, over all $f\in\cS$, are exactly the values $Q_f(z_\theta,\overline{z_\theta})$, over all $f\in\cS$ and $0<\theta\le\pi$. We measure $\theta$ in degrees when we name intervals of angles, so that $0<\theta\le180^\circ$. Figure~\ref{fig:pairs} shows this pair.\begin{figure}[ht]
\centering
\begin{minipage}[c]{0.42\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/fig_pairs.pdf}
\end{minipage}\hfill
\begin{minipage}[c]{0.54\textwidth}
\caption{The pair $z_\theta=\frac12e^{i\theta/2}$ and $\overline{z_\theta}$ of \eqref{eq:ztheta} on the circle $|z|=\frac12$, drawn for $\theta=100^\circ$; the dashed circle is $|z|=1$. The thick arc is the path of $z_\theta$ for $0<\theta\le180^\circ$, in the three line styles of Figure~\ref{fig:before-after}(b), each part labelled by the section that treats those angles: $0<\theta\le\theta_0$ (Section~\ref{sec:near}), $50.3^\circ\le\theta\le135^\circ$ (Section~\ref{sec:middle}) and $135^\circ\le\theta\le180^\circ$ (Section~\ref{sec:far}). The square is the point $\frac12$.}\label{fig:pairs}
\end{minipage}
\end{figure}

\begin{proposition}\label{prop:reduction}
Suppose that $\re Q_f(z_\theta,\overline{z_\theta})>0$ for every $f\in\cS$ and every $\theta\in(0,\pi]$. Then Theorems~\ref{thm:main} and~\ref{thm:circle} hold.
\end{proposition}

\begin{proof}
By the discussion above, $\re Q_f(z,w)>0$ for every $f\in\cS$ and all distinct $z,w$ with $|z|=|w|=\frac12$. For $0<r<\frac12$ and distinct $z,w$ with $|z|=|w|=r$, Lemma~\ref{lem:normalize} gives $Q_f(z,w)=Q_F\bigl(z/(2r),w/(2r)\bigr)$ with $F\in\cS$ and $|z/(2r)|=|w/(2r)|=\frac12$; so $\re Q_f(z,w)>0$ there too. This is Theorem~\ref{thm:circle}. In particular $Q_f(z,w)\ne0$ for distinct $z,w$ on the circle $|z|=\frac12$, so $\Gamma f$ is injective on that circle by Lemma~\ref{lem:identity}. The function $\Gamma f$ is holomorphic on $\D$, a neighbourhood of $\overline{\D}_{1/2}$, so Lemma~\ref{lem:circle} shows that $\Gamma f$ is injective on $\overline{\D}_{1/2}$. This is Theorem~\ref{thm:main}.
\end{proof}

The constant $\frac12$ cannot be enlarged; this is Robinson's observation \cite[p.~18]{Rob47}, and we record it with its short proof.

\begin{proposition}\label{prop:sharp}
For the Koebe function $k(z)=z/(1-z)^2$,
\[
 \Gamma k(z)=\frac{z}{(1-z)^3},\qquad (\Gamma k)'(z)=\frac{1+2z}{(1-z)^4}.
\]
Hence $(\Gamma k)'(-\frac12)=0$, and $\Gamma k$ is not injective on $\D_r$ for any $r>\frac12$.
\end{proposition}

\begin{proof}
Since $zk(z)=z^2/(1-z)^2$, we get $(zk(z))'=2z/(1-z)^3$, which is $2\,\Gamma k(z)$; differentiating once more gives $(\Gamma k)'$. A nonconstant holomorphic function $g$ with $g'(z_0)=0$ at an interior point $z_0$ takes every value near $g(z_0)$ at least twice near $z_0$ \cite[Chapter~4, Section~3.3]{Ahl79}, so $\Gamma k$ is not injective on any disc containing $z_0=-\frac12$. For $r>\frac12$ the disc $\D_r$ contains $-\frac12$.
\end{proof}

Near the diagonal $z=w$ no positive lower bound uniform in $\theta$ exists: as $z$ and $w$ tend to $-\frac12$ along the circle, $Q_k(z,w)$ tends to $0$. In the normalized position \eqref{eq:ztheta} this happens for the rotation $k_\pi(z)=-k(-z)$ as $\theta\to0$, and Section~\ref{sec:near} gives the lower bound $\re Q_f(z_\theta,\overline{z_\theta})\ge\sin^2(\theta/2)/80$ for small $\theta$, which tends to $0$ at the same rate, like $\sin^2(\theta/2)$ (see \eqref{eq:Qk}). Figure~\ref{fig:koebe} shows the image of the circle $|z|=r$ under $\Gamma k$ for $r=0.3$, $r=\frac12$ and $r=0.6$.\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_koebe.pdf}
\caption{The image of the circle $|z|=r$ under $\Gamma k(z)=z/(1-z)^3$ (Proposition~\ref{prop:sharp}), enlarged near the point $\Gamma k(-r)$, which is the dot; each inset shows the whole image curve, with the enlarged window dashed. (a) $r=0.3$. (b) $r=\frac12$: the dot is the point $\Gamma k(-\frac12)$ of Proposition~\ref{prop:sharp}. (c) $r=0.6$.}\label{fig:koebe}
\end{figure}

\section{Classical tools}\label{sec:tools}

This section collects the results from the theory of univalent functions that the proof uses.

\subsection{Disc automorphisms and coefficients}
For $f\in\cS$ and $a\in\D$ the \emph{Koebe transform}
\begin{equation}\label{eq:koebetransform}
 f_a(u)=\frac{f\bigl(\frac{u+a}{1+\bar a u}\bigr)-f(a)}{(1-|a|^2)f'(a)}
\end{equation}
again belongs to $\cS$ \cite[Chapter~2]{Dur83}: it is $f$ composed with a disc automorphism, followed by an affine normalization, and $f'(a)\ne0$ because $f$ is injective. The coefficients of every $f(z)=z+\sum_{n\ge2}a_nz^n$ in $\cS$ satisfy
\begin{equation}\label{eq:debranges}
 |a_n|\le n\qquad(n\ge2)
\end{equation}
by de Branges' theorem \cite{deB85}. For a function $g(\zeta)=\zeta+b_0+\sum_{n\ge1}b_n\zeta^{-n}$ that is holomorphic and injective in $|\zeta|>1$, the area theorem of Gronwall \cite{Gro14}, \cite[Chapter~2]{Dur83} states
\begin{equation}\label{eq:area}
 \sum_{n\ge1}n|b_n|^2\le1 .
\end{equation}
Section~\ref{sec:near} applies \eqref{eq:koebetransform}--\eqref{eq:area} to the Koebe transform of $f$ at the midpoint of a pair of points on the circle $|z|=\frac12$.

\subsection{The Grunsky matrix}
Let $g\in\cS$. The function $(g(s)-g(t))/(s-t)$, extended by $g'(s)$ on the diagonal, has no zero on $\D\times\D$ and equals $1$ at the origin, and so does $g(s)/s$ on $\D$. Hence these functions have logarithms that are holomorphic on $\D\times\D$ (or $\D$) and vanish at the origin. With these branches, the \emph{Grunsky kernel} of $g$ is the holomorphic function on $\D\times\D$
\begin{equation}\label{eq:kernel}
 K_g(s,t)=\log\frac{g(s)-g(t)}{s-t}-\log\frac{g(s)}{s}-\log\frac{g(t)}{t}=\sum_{n,m\ge1}\gamma_{nm}\,s^nt^m ;
\end{equation}
the double series converges absolutely on $\D\times\D$ \cite[Section~2.2]{Hor90}, and it starts at $n,m\ge1$ because $K_g$ vanishes when $s=0$ or $t=0$. Its coefficients $\gamma_{nm}=\gamma_{mn}$ are the Grunsky coefficients of $g$, and the matrix
\[
 C(g)=\bigl(\sqrt{nm}\,\gamma_{nm}\bigr)_{n,m\ge1}
\]
is the \emph{Grunsky matrix} of $g$. Putting $G(\zeta)=1/g(1/\zeta)$ turns \eqref{eq:kernel} into the Grunsky kernel of a function $G$ univalent in $|\zeta|>1$, and the strong Grunsky inequality \cite{Gru39}, \cite[Theorem~3.1]{Pom75} for $G$ says that $C(g)$ is a complex symmetric operator on $\ell^2$ of norm at most $1$. In particular, for all $x,y\in\ell^2$,
\begin{equation}\label{eq:cauchy}
 \bigl|x^\T C(g)\,y\bigr|\le\|x\|\,\|y\| ,
\end{equation}
where $x^\T y=\sum_nx_ny_n$ is the bilinear (not Hermitian) product and $\|x\|^2=\sum_n|x_n|^2$. The same bound holds for every principal block of $C(g)$ and for every compression $V^\T C(g)V$ by a matrix $V$ with orthonormal columns.

\subsection{The odd square root}
For $f\in\cS$ let
\[
 h(s)=\sqrt{f(s^2)}=s\exp\Bigl(\tfrac12\log\frac{f(s^2)}{s^2}\Bigr)\qquad(s\in\D),
\]
with the logarithm that vanishes at $s=0$. Then $h$ is odd, $h(s)^2=f(s^2)$, and $h\in\cS$: if $h(s)=h(t)$ then $f(s^2)=f(t^2)$, so $t=\pm s$, and $t=-s$ forces $h(s)=-h(s)=0$, so $s=0=t$. Because $h$ is odd, $K_h(-s,-t)=K_h(s,t)$, so $\gamma_{nm}(h)=0$ unless $n+m$ is even. The Grunsky matrix of $h$ therefore splits into the block $O$ of odd indices and the block $E$ of even indices, and both are complex symmetric contractions. For $s\in\D$ put
\[
 a(s)=\Bigl(\frac{s^n}{\sqrt n}\Bigr)_{n\ \mathrm{odd}},\qquad a_e(s)=\Bigl(\frac{s^n}{\sqrt n}\Bigr)_{n\ \mathrm{even}},
\]
so that $\sum_{n,m\ \mathrm{odd}}\gamma_{nm}(h)s^nt^m=a(s)^\T O\,a(t)$, and similarly for the even indices. We also write
\[
 p(z)=\frac{zf'(z)}{f(z)}\qquad(z\in\D),
\]
which has no zero in $\D$ and equals $1$ at $z=0$, and $\log p$ for its logarithm that vanishes at $0$.\needspace{6\baselineskip}

\begin{lemma}\label{lem:split}
Let $f\in\cS$, let $h$ be its odd square root, and let $s,t\in\D$ with $z=s^2$ and $w=t^2$. Then:
\begin{enumerate}
\item $\displaystyle 2\,a(s)^\T O\,a(t)=K_h(s,t)-K_h(s,-t)$, and for $s\ne\pm t$
 \[\exp\bigl(2\,a(s)^\T O\,a(t)\bigr)=\frac{h(s)-h(t)}{h(s)+h(t)}\cdot\frac{s+t}{s-t};\]
\item $\displaystyle 2\,a_e(s)^\T E\,a_e(t)=K_h(s,t)+K_h(s,-t)=K_f(z,w)$;
\item $\log p(z)=2\,a(s)^\T O\,a(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In $K_h(s,t)-K_h(s,-t)=\sum\gamma_{nm}s^nt^m(1-(-1)^m)$ only odd $m$ survive, and then only odd $n$; this is $2a(s)^\T Oa(t)$. Since $h(-t)/(-t)=h(t)/t$, the terms $\log(h(s)/s)$ and $\log(h(t)/t)$ cancel in the difference, which leaves the logarithm of the displayed product. The same computation with the sum keeps the even indices; there $h(s)^2-h(t)^2=f(z)-f(w)$, $s^2-t^2=z-w$ and $2\log(h(s)/s)=\log(f(z)/z)$, which gives (ii), because both sides of (ii) are holomorphic on $\D\times\D$, vanish at the origin, and have the same exponential. For (iii) let $t\to s$ in (i): the product tends to $s\,h'(s)/h(s)$, and differentiating $h(s)^2=f(s^2)$ gives $s\,h'(s)/h(s)=s^2f'(s^2)/f(s^2)=p(z)$. Both sides of (iii) are holomorphic in $s$ and vanish at $s=0$, so the branches agree.
\end{proof}

Comparing coefficients in (ii) shows that the even block is the Grunsky matrix of $f$ itself: $E_{2n,2m}=\sqrt{nm}\,\gamma_{nm}(f)$, that is, $E=C(f)$ after the index $2n$ is renamed $n$. With $\alpha(z)=(z^n/\sqrt n)_{n\ge1}$ this reads
\begin{equation}\label{eq:Kf}
 K_f(z,w)=\alpha(z)^\T C(f)\,\alpha(w)\qquad(z,w\in\D).
\end{equation}

On the circle $|z|=\frac12$, that is $|s|^2=\frac12$, the vectors $a(s)$ and $a_e(s)$ have the following norms and bilinear squares:
\begin{equation}\label{eq:gram}
\begin{aligned}
 \|a(s)\|^2&=\artanh\tfrac12, & a(s)^\T a(s)&=\artanh z,\\
 \|a_e(s)\|^2&=-\tfrac12\log\tfrac34, & a_e(s)^\T a_e(s)&=-\tfrac12\log(1-z^2).
\end{aligned}
\end{equation}
These follow from $\sum_{n\ \mathrm{odd}}x^n/n=\artanh x$ and $\sum_{n\ \mathrm{even}}x^n/n=-\frac12\log(1-x^2)$, with $x=|s|^2$ or $x=s^2$.

\section{Small angles: \texorpdfstring{$0<\theta\le\theta_0$}{0 < theta <= theta0}}\label{sec:near}

Let $\theta_0=2\arcsin\frac{17}{40}$, about $50.30^\circ$. This section proves the following bound.

\begin{proposition}\label{prop:near}
For every $f\in\cS$ and every $\theta\in(0,\theta_0]$,
\[
 \re Q_f(z_\theta,\overline{z_\theta})\ge\frac{\sin^2(\theta/2)}{80}.
\]
\end{proposition}

As at the end of Section~\ref{sec:reduction}, the quotient of the Koebe function is of the exact order $\sin^2(\theta/2)$ here, by \eqref{eq:Qk} below. So the bound of Proposition~\ref{prop:near} cannot hold with a fixed positive constant in place of $\sin^2(\theta/2)/80$, and every estimate must keep track of this order.

The proof compares $f$ with explicit functions in $\cS$, one for each complex number $c$ with $|c|\le1$. We move the midpoint of the pair to the origin by a disc automorphism. The resulting Koebe transform of $f$ has a second coefficient $2c$ with $|c|\le1$, and we compare it with the function $u/(1-cu)^2$, which has the same second coefficient; for $c=1$ this is the Koebe function. Three facts then give the proposition. First, the quotient of the comparison function exceeds that of the Koebe function by a definite multiple of $1-\re c$ (Lemma~\ref{lem:model}). Second, the area theorem bounds all the remaining coefficients of the Koebe transform in terms of $1-|c|^2\le2(1-\re c)$, so the difference between $f$ and its comparison function can be estimated to first and second order in these coefficients (Lemmas~\ref{lem:firstvar} and~\ref{lem:second}). Third, two explicit inequalities, checked on each of $256$ cells in exact rational arithmetic, show that the gain of the first fact outweighs the losses in the second (Lemma~\ref{lem:cells}).

\subsection{The pair seen from its midpoint}\label{sec4:midpoint}
Let $0<\theta\le\theta_0$ and put
\[
 \tau=\tfrac12\cos\tfrac\theta2,\qquad y=\tfrac12\sin\tfrac\theta2,\qquad\text{so that}\quad z_\theta=\tau+iy,\quad \tau^2+y^2=\tfrac14 .
\]
By Lemma~\ref{lem:normalize} with $\phi=\pi$, the function $g(z)=-f(-z)$ belongs to $\cS$, and
\[
 Q_f(z_\theta,\overline{z_\theta})=Q_g(-\tau-iy,-\tau+iy).
\]
As $f\mapsto g$ is a bijection of $\cS$ and $Q$ is symmetric, Proposition~\ref{prop:near} is equivalent to
\begin{equation}\label{sec4:goal}
 \re Q_f(-\tau+iy,-\tau-iy)\ge\frac{y^2}{20}\qquad(f\in\cS,\ 0<y\le y_0),\qquad y_0=\tfrac{17}{80},
\end{equation}
because $\sin^2(\theta/2)/80=y^2/20$ and $\theta\le\theta_0$ means $y\le y_0$. From $\tau^2=\frac14-y^2\ge\frac{1311}{6400}>\bigl(\frac{9}{20}\bigr)^2$ we have $\frac{9}{20}<\tau<\frac12$, and we put
\[
 \Psi=1-\tau^2\in\bigl[\tfrac34,1\bigr],\qquad \tau_1=\frac\tau \Psi\le\frac23 .
\]

Fix $f\in\cS$. By \eqref{eq:koebetransform} with $a=-\tau$, the Koebe transform
\[
 f_{-\tau}(u)=\frac{f\bigl(\frac{u-\tau}{1-\tau u}\bigr)-f(-\tau)}{\Psi\,f'(-\tau)}=u+Au^2+\cdots
\]
belongs to $\cS$, and Bieberbach's inequality, the case $n=2$ of \eqref{eq:debranges}, gives $|A|\le2$ \cite[Chapter~2]{Dur83}. We write $c=A/2$, so $|c|\le1$, and
\[
 \varkappa=2(1-\re c)\in[0,4],\qquad \eta=1-|c|^2\in[0,1].
\]
The quantity $\varkappa $ measures how far $f_{-\tau}$ is from the Koebe function in its second coefficient. The quantity $\eta$ controls all the other coefficients, as follows. Since $f_{-\tau}(u)/u$ has no zero in $\D$, the function
\[
 G_\tau(\zeta)=\Bigl(f_{-\tau}\bigl(\zeta^{-2}\bigr)\Bigr)^{-1/2}=\zeta-c\,\zeta^{-1}+\sum_{j\ge2}b_{2j-1}\,\zeta^{1-2j}\qquad(|\zeta|>1),
\]
with the branch that behaves like $\zeta$ at infinity, is holomorphic and odd. It is injective: $G_\tau(\zeta_1)=G_\tau(\zeta_2)$ forces $\zeta_2^2=\zeta_1^2$, and $\zeta_2=-\zeta_1$ would give $G_\tau(\zeta_1)=0$, which is impossible. The area theorem \eqref{eq:area} for $G_\tau$ reads $|c|^2+\sum_{j\ge2}(2j-1)|b_{2j-1}|^2\le1$, that is,
\begin{equation}\label{sec4:area}
 \sum_{j\ge2}(2j-1)\,|b_{2j-1}|^2\le\eta .
\end{equation}
Since $\re c=1-\frac \varkappa 2$ and $|c|\ge|\re c|$, we have $\eta\le \varkappa-\frac{\varkappa^2}{4}$. In particular $\varkappa=0$ forces $c=1$, $\eta=0$ and $b_{2j-1}=0$ for all $j$, that is, $f_{-\tau}=k$. When $\varkappa >0$ we put
\begin{equation}\label{sec4:rho}
 \rho=\frac\eta \varkappa\in\Bigl[0,1-\frac \varkappa 4\Bigr],\qquad\text{so that}\quad \varkappa\le4(1-\rho)\quad\text{and}\quad |c-\rho|=1-\rho ;
\end{equation}
the last identity is the definition $\eta=\rho \varkappa $ written out. Thus $\rho$ measures how much of the defect $\varkappa $ is available to the coefficients $b_{2j-1}$.

Now we express $Q_f$ through $f_{-\tau}$. For small $\xi$ put
\[
 \Pi(\xi)=\frac{f(-\tau+\xi)-f(-\tau)}{f'(-\tau)}=\sum_{n\ge1}\pi_n\xi^n .
\]
The automorphism $u\mapsto\frac{u-\tau}{1-\tau u}$ sends $u=\xi/(\Psi+\tau\xi)$ to $-\tau+\xi$, so $\Pi(\xi)=\Psi\,f_{-\tau}\bigl(\xi/(\Psi+\tau\xi)\bigr)$. Since $f_{-\tau}(u)=u\bigl(1-cu+\sum_{j\ge2}b_{2j-1}u^j\bigr)^{-2}$ by the definition of $G_\tau$, a short computation gives
\begin{equation}\label{sec4:Pi}
 \Pi=\frac{N}{(1-\nu\xi+B)^2},\qquad N(\xi)=\xi(1+\tau_1\xi),\qquad B(\xi)=\sum_{j\ge2}\frac{b_{2j-1}\,\xi^j}{\Psi\,(\Psi+\tau\xi)^{j-1}},
\end{equation}
with $\nu=(c-\tau)/\Psi$. In particular $\pi_1=1$ and $\pi_2=(2c-\tau)/\Psi$. Figure~\ref{fig:near} shows the pair and its midpoint in the variables $z$ and $u$.

\begin{lemma}\label{lem:Qformula}
Let $\Pi_o(\xi)=\bigl(\Pi(\xi)-\Pi(-\xi)\bigr)/(2\xi)$, $Q_0=2(1-2\tau c)/\Psi$, and
\[
 \Upsilon(\xi)=\sum_{j\ge1}\bigl[(2j+2\tau\pi_2)\,\pi_{2j+1}-2\tau(j+1)\,\pi_{2j+2}\bigr]\xi^{2j-2}.
\]
Then $Q_f(-\tau+\xi,-\tau-\xi)=Q_0+\xi^2\,\Upsilon(\xi)/\Pi_o(\xi)$. In particular, at $\xi=iy$,
\begin{equation}\label{sec4:QDT}
 Q_f(-\tau+iy,-\tau-iy)=Q_0-y^2T,\qquad T=\frac{\Upsilon(iy)}{\Pi_o(iy)} .
\end{equation}
\end{lemma}

\begin{proof}
Since $f(-\tau\pm\xi)-f(-\tau)=f'(-\tau)\Pi(\pm\xi)$ and $f'(-\tau\pm\xi)=f'(-\tau)\Pi'(\pm\xi)$,
\begin{align*}
 Q_f(-\tau+\xi,-\tau-\xi)&=1+\frac{(-\tau+\xi)\Pi'(\xi)+(\tau+\xi)\Pi'(-\xi)}{\Pi(\xi)-\Pi(-\xi)}\\
 &=1+\frac{\sum_{m\ge0}(2m+1)\pi_{2m+1}\xi^{2m}-2\tau\sum_{m\ge1}m\,\pi_{2m}\xi^{2m-2}}{\Pi_o(\xi)} ,
\end{align*}
where we collected the odd and even powers and divided numerator and denominator by $2\xi$. Subtract $Q_0=2-2\tau\pi_2$: the constant term of the resulting numerator is $1+\pi_1-2\tau\pi_2-Q_0=0$, and its coefficient of $\xi^{2j}$, $j\ge1$, is $(2j+2-Q_0)\pi_{2j+1}-2\tau(j+1)\pi_{2j+2}$, which is the $j$th coefficient of $\Upsilon$ because $2-Q_0=2\tau\pi_2$.
\end{proof}

The number $Q_0=2+zf''(z)/f'(z)$ at $z=-\tau$ is the diagonal value of $Q_f$. For fixed $\tau$ it depends only on $c$, and so does $\pi_2$.\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_near.pdf}
\caption{The pair of Section~\ref{sec4:midpoint}, drawn for $\theta=40^\circ$. (a) The points $-\tau\pm iy$ (dots) on the circle $|z|=\frac12$, their midpoint $-\tau$ (cross) and the point $-\frac12$ of Proposition~\ref{prop:sharp} (square); the dashed segment joins the two points. (b) The same points in the variable $u$ of the Koebe transform $f_{-\tau}$, where $z=\frac{u-\tau}{1-\tau u}$: the midpoint is at $u=0$, the solid curve is the image of the circle $|z|=\frac12$, and the dashed circle is $|u|=1$.}\label{fig:near}
\end{figure}

\subsection{The comparison function}\label{sec4:model}
For $|c|\le1$ the function $u/(1-cu)^2=k(cu)/c$ (read as $u$ when $c=0$) belongs to $\cS$. It is what $f_{-\tau}$ would be if all $b_{2j-1}$ were $0$. We mark with a hat every quantity computed with $b_{2j-1}=0$ for all $j$ and the same $\tau$ and $c$; thus $\hat\Pi=N/(1-\nu\xi)^2$, and $\hat T$, $\hat Q=Q_0-y^2\hat T$ are given by \eqref{sec4:QDT} with $\hat\Pi$ in place of $\Pi$. As $Q_0$ and $\pi_2$ depend only on $c$,
\begin{equation}\label{sec4:diff}
 Q_f(-\tau+iy,-\tau-iy)-\hat Q=-y^2\bigl(T-\hat T\bigr).
\end{equation}
Here $\hat\Pi=N/(1-\nu\xi)^2$, which is \eqref{sec4:Pi} with $B=0$, and $\hat\Pi_o(iy)=(\hat\Pi(iy)-\hat\Pi(-iy))/(2iy)$ is the first formula below; $\hat T=\hat\Upsilon(iy)/\hat\Pi_o(iy)$ by Lemma~\ref{lem:Qformula}. With $\nu(\nu+2\tau_1)=(c^2-\tau^2)/\Psi^2$,
\begin{equation}\label{sec4:hat}
\begin{gathered}
 \hat\Pi_o(iy)=\frac{1-\nu(\nu+2\tau_1)y^2}{(1+\nu^2y^2)^2},\qquad
 \hat Q=\frac{Q_0-y^2\bigl(6\nu^2+8\tau_1\nu-4\tau\nu^3-6\tau\tau_1\nu^2\bigr)}{(1+\nu^2y^2)\bigl(1-\nu(\nu+2\tau_1)y^2\bigr)},\\
 \hat T=\frac{-4\tau\nu^3+\bigl(6+\frac{2\tau^2}{\Psi}\bigr)\nu^2+\frac{4\tau}{\Psi^2}\nu-Q_0\,(\nu^4+2\tau_1\nu^3)\,y^2}{1-2\tau_1\nu y^2-(\nu^4+2\tau_1\nu^3)\,y^4}.
\end{gathered}
\end{equation}
Since $|c-\tau|\le1+\tau$ we have $|\nu|\le1/(1-\tau)\le2$, and $|\nu(\nu+2\tau_1)|\le(1+\tau^2)/\Psi^2\le\frac{20}9$. For $\frac9{20}\le\tau\le\frac12$ and $y^2=\frac14-\tau^2\le\frac{19}{400}$ the denominators in \eqref{sec4:hat} therefore stay away from $0$, and $\hat Q$, $\hat T$ are holomorphic functions of $c$ on a neighbourhood of the closed disc $|c|\le1$. For $c=1$ we obtain the Koebe value
\begin{equation}\label{eq:Qk}
 Q_k=\frac{\frac12-\tau}{\frac34\bigl(\frac54+2\tau\bigr)}=\frac{y^2}{(\frac12+\tau)\frac34(\frac54+2\tau)}\ge\frac{16}{27}\,y^2 ,
\end{equation}
using $y^2=(\frac12-\tau)(\frac12+\tau)$ and $\tau\le\frac12$. As $f_{-\tau}=k$ when $f=k$, this is the quotient of the Koebe function itself at the pair $-\tau\pm iy$.

\begin{lemma}\label{lem:model}
Let $\frac9{20}\le\tau<\frac12$, $\Psi=1-\tau^2$, $\tau_1=\tau/\Psi$ and $y^2=\frac14-\tau^2$. For $|c|\le1$ put $\nu=(c-\tau)/\Psi$, $Q_0=2(1-2\tau c)/\Psi$ and
\[
 \hat Q(\tau,c)=\frac{Q_0-y^2\bigl(6\nu^2+8\tau_1\nu-4\tau\nu^3-6\tau\tau_1\nu^2\bigr)}{(1+\nu^2y^2)\bigl(1-\nu(\nu+2\tau_1)y^2\bigr)},\qquad
 Q_k(\tau)=\frac{\frac12-\tau}{\frac34\bigl(\frac54+2\tau\bigr)} .
\]
If $c\ne1$, $\varkappa=2(1-\re c)$, $\eta=1-|c|^2$ and $\rho=\eta/\varkappa $, then
\[
 \re\hat Q(\tau,c)\ge Q_k(\tau)+\varkappa\,m(\rho)\ge\frac{16}{27}y^2+\varkappa\,m(\rho),\qquad m(\rho)=\frac{22}{25}+\frac{21}{100}\rho .
\]
\end{lemma}

\begin{proof}
First let $|c|=1$ and $c_1=\re c$, so $\varkappa=2(1-c_1)$ and $\eta=\rho=0$. We claim
\begin{equation}\label{sec4:circle}
 \re\hat Q\ge Q_k+\tfrac{13}{10}\varkappa-\tfrac{21}{200}\varkappa^2=Q_k+(1-c_1)\Bigl(\tfrac{109}{50}+\tfrac{21}{50}c_1\Bigr).
\end{equation}
Let $\mathcal P(c)$ and $\mathcal J(c)$ be $\Psi^4$ times the numerator and the denominator of $\hat Q$ in \eqref{sec4:hat}, so that $\hat Q=\mathcal P/\mathcal J$ and $\mathcal J(c)=\bigl(\Psi^2+(c-\tau)^2y^2\bigr)\bigl(\Psi^2-(c^2-\tau^2)y^2\bigr)$. Since $\Psi\nu=c-\tau$ and $\Psi\tau_1=\tau$, they are polynomials in $c$ of degrees $3$ and $4$ whose coefficients are polynomials in $\tau$ with rational coefficients. On $|c|=1$ we have $c^i\bar c^{\,l}=c^{i-l}$ and $\re c^n=\mathcal T_n(c_1)$, the Chebyshev polynomial, so $\mathcal A=\re\bigl(\mathcal P\,\overline{\mathcal J}\bigr)$ and $|\mathcal J|^2>0$ are polynomials in $(\tau,c_1)$, and $\re\hat Q=\mathcal A/|\mathcal J|^2$. With $Q_k=n_k/d_k$, $n_k=\frac12-\tau$, $d_k=\frac34(\frac54+2\tau)$, the polynomial $d_k\mathcal A-n_k|\mathcal J|^2$ vanishes at $c_1=1$, because $\hat Q=Q_k$ at $c=1$. So
\[
 \mathcal F(\tau,c_1)=\frac{d_k\mathcal A-n_k|\mathcal J|^2}{1-c_1}-d_k\,|\mathcal J|^2\Bigl(\tfrac{109}{50}+\tfrac{21}{50}c_1\Bigr)
\]
is a polynomial, of degree $11$ in $\tau$ and $5$ in $c_1$, and \eqref{sec4:circle} is equivalent to $\mathcal F\ge0$ on $[\frac9{20},\frac12]\times[-1,1]$. Substitute $\tau=(\frac9{20}+\frac{s_\tau}2)/(1+s_\tau)$ and $c_1=(s_c-1)/(s_c+1)$, which map $s_\tau,s_c\in[0,\infty]$ onto these intervals, and multiply by $(1+s_\tau)^{11}(1+s_c)^5$. The result is a polynomial in $s_\tau$ and $s_c$ whose $72$ coefficients, computed exactly in \cite{Repo}, are all positive. Hence $\mathcal F>0$ on the rectangle, and \eqref{sec4:circle} holds.

Now let $|c|\le1$. For fixed $\tau$ the function $\re\hat Q$ is harmonic in $c$ near the closed disc. On the circle, $\varkappa^2=4(1-\re c)^2=6-8\re c+2\re(c^2)$, and the right-hand side is harmonic and equals $\varkappa^2+2\eta$ inside. So $\re\hat Q-Q_k-\frac{13}{10}\varkappa+\frac{21}{200}(\varkappa^2+2\eta)$ is harmonic, and by \eqref{sec4:circle} it is nonnegative on $|c|=1$, hence on the whole disc. Finally $\eta=\rho \varkappa $ and $\varkappa\le4(1-\rho)$ give $\frac{21}{200}(\varkappa^2+2\eta)\le \varkappa\bigl(\frac{21}{50}-\frac{21}{100}\rho\bigr)$, and $\frac{13}{10}-\frac{21}{50}=\frac{22}{25}$. The second inequality is \eqref{eq:Qk}.
\end{proof}

\subsection{Majorants}\label{sec4:majorants}
The rest of the proof bounds the difference in \eqref{sec4:diff}. Split $T-\hat T=\dot T+(T-\hat T-\dot T)$, where $\dot T$ is the part of first order in the coefficients $b_{2j-1}$ (Section~\ref{sec4:first}); then
\[
 \re Q_f(-\tau+iy,-\tau-iy)\ge\re\hat Q-y^2|\dot T|-y^2|T-\hat T-\dot T| .
\]
Lemma~\ref{lem:model} bounds $\re\hat Q$ from below. Lemmas~\ref{lem:firstvar} and~\ref{lem:second} bound the other two terms, through the majorants of Lemma~\ref{lem:majorants}. These two lemmas assume upper bounds (\emph{caps}) $|\nu|\le\nu^+$ and $\eta\le\eta^+$; Lemma~\ref{lem:nucap} gives them on each cell of values of $\rho$. Lemma~\ref{lem:cells} states that, on each of $256$ cells, the two losses are smaller than the margin by which the bound of Lemma~\ref{lem:model} exceeds $y^2/20$.

For power series $F(\xi)=\sum F_n\xi^n$ and $Z(x)$ with nonnegative coefficients $[x^n]Z$ we write $F\ll Z$ if $|F_n|\le[x^n]Z$ for every $n$. Then $|F(\xi)|\le Z(|\xi|)$ wherever $Z$ converges, the relation is preserved by sums and products, and $(1-F)^{-1}\ll(1-Z)^{-1}$ if $F(0)=Z(0)=0$. All majorants below are rational functions of $x$ with nonnegative coefficients; their denominators are products of $1-\frac23x$, $1-2x$, $1-\nu^+x$ with $\nu^+\le2$, and of the function $\mathcal Y$ of Lemma~\ref{lem:second}, so they converge for $|x|\le\frac14$, beyond $y_0=\frac{17}{80}$. For such a majorant $Z$ with $[x]Z=[x^2]Z=0$, put
\[
 \mathfrak h[Z](x)=\frac{Z(x)-Z(-x)}{2x},\qquad
 \mathfrak w[Z](x)=\frac{xZ_{\mathrm{odd}}'(x)+\frac73Z_{\mathrm{odd}}(x)}{x^3}+\frac{Z_{\mathrm{even}}'(x)}{2x^3},
\]
where $Z_{\mathrm{odd}}$ and $Z_{\mathrm{even}}$ are the odd and even parts of $Z$. In terms of coefficients,
\[
 \mathfrak h[Z]=\sum_{j\ge1}\bigl([x^{2j+1}]Z\bigr)x^{2j},\qquad
 \mathfrak w[Z]=\sum_{j\ge1}\Bigl[\bigl(2j+\tfrac{10}3\bigr)[x^{2j+1}]Z+(j+1)[x^{2j+2}]Z\Bigr]x^{2j-2};
\]
both increase with $x\ge0$. The weights $2j+\frac{10}3$ and $j+1$ bound the factors $2j+2\tau\pi_2$ and $2\tau(j+1)$ in the coefficients of $\Upsilon$ in Lemma~\ref{lem:Qformula}, because $2\tau\le1$ and $|\pi_2|\le\frac{10}3$ (proof of Lemma~\ref{lem:majorants}(i)). In the closed form, $xZ_{\mathrm{odd}}'(x)$ gives the part $2j+1$ of the weight $2j+\frac{10}3$, and $\frac73Z_{\mathrm{odd}}(x)$ gives the rest.

\begin{lemma}\label{lem:majorants}
Let $\frac9{20}\le\tau\le\frac12$ and $0<y\le y_0$.
\begin{enumerate}
\item Let $\Delta\Pi=\sum_{n\ge3}\Delta\pi_n\xi^n\ll Z$, and let $\Delta\Pi_o$ and $\Delta\Upsilon$ be formed from the $\Delta\pi_n$ by the linear rules of Lemma~\ref{lem:Qformula}, with the coefficient $\pi_2=(2c-\tau)/\Psi$ kept fixed. Then $|\Delta\Pi_o(iy)|\le\mathfrak h[Z](y)$ and $|\Delta\Upsilon(iy)|\le\mathfrak w[Z](y)$. This applies to the difference of two functions of the form \eqref{sec4:Pi} with the same $\tau$ and $c$, and to their derivatives with respect to the $b_{2j-1}$.
\item For every $f\in\cS$, $|\Pi_o(iy)-1|\le\varsigma(y)$, where $\varsigma(y)=\dfrac{16y^2}{3(1-4y^2)^2}+\dfrac{4y^2}{1-4y^2}$.
\item $B\ll\sqrt\eta\,B_1$ and $B^2\ll\eta\,B_2$, where
\[
 B_1(x)=\frac{16}{15}\,\frac{x^2}{1-2x},\qquad
 B_2(x)=\frac{256}{243}\,\frac{x^4}{(1-\frac23x)^2}+\frac{4096}{3645}\,\frac{x^5}{(1-\frac23x)^2(1-2x)} .
\]
\item If $|\nu|\le\nu^+\le2$, then $|\hat T|\le T^+$ and $|\hat\Pi_o(iy)|\ge\hat\Pi_-$, where
\[
 T^+=\frac{2(\nu^+)^3+\frac{20}3(\nu^+)^2+\frac{32}9\nu^++\frac{16}3\bigl((\nu^+)^4+\frac43(\nu^+)^3\bigr)y_0^2}{1-\frac43\nu^+y_0^2-\bigl((\nu^+)^4+\frac43(\nu^+)^3\bigr)y_0^4},\quad
 \hat\Pi_-=\frac{1-\min\bigl(\frac{20}9,(\nu^+)^2+\frac43\nu^+\bigr)y_0^2}{\bigl(1+(\nu^+)^2y_0^2\bigr)^2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For fixed $\pi_2$, $\Pi_o-1$ and $\Upsilon$ are linear in $(\pi_n)_{n\ge3}$, and the coefficients of $\Upsilon$ in Lemma~\ref{lem:Qformula} are bounded by $2j+\frac{10}3$ and $j+1$, because $2\tau\le1$ and $|\pi_2|\le(2+\tau)/\Psi\le\frac{10}3$. Two functions of the form \eqref{sec4:Pi} with the same $\tau$ and $c$ have the same $\pi_1=1$ and $\pi_2$, so their difference starts at $\xi^3$.

(ii) We have $\Pi(\xi)=\Psi f_{-\tau}(u)$ with $u=(\xi/\Psi)(1+\tau_1\xi)^{-1}$, and the coefficients of $f_{-\tau}$ satisfy \eqref{eq:debranges}. Expanding,
\[
 |\pi_n|\le \Psi^{1-n}\sum_{l=1}^n l\binom{n-1}{l-1}\tau^{n-l}=\frac{n+\tau}{(1+\tau)(1-\tau)^{n-1}}\le\frac23\Bigl(n+\frac12\Bigr)2^{n-1};
\]
the last bound is the value at $\tau=\frac12$, and the middle expression increases with $\tau$ for $n\ge2$. Since $\Pi_o(\xi)-1=\sum_{j\ge1}\pi_{2j+1}\xi^{2j}$, summing $\frac23(2j+\frac32)(4y^2)^j$ over $j\ge1$ gives $\varsigma(y)$.

(iii) Each $1/(\Psi+\tau\xi)$ is $\ll\frac43(1-\frac23x)^{-1}$, because $\Psi\ge\frac34$ and $\tau_1\le\frac23$. By \eqref{sec4:area}, $|b_{2j-1}|\le\sqrt{\eta/(2j-1)}\le\sqrt{\eta/3}$, so
\[
 B\ll\sqrt{\eta/3}\,\Bigl(\frac43x\Bigr)^2\sum_{j\ge2}\Bigl(\frac43x\Bigr)^{j-2}\Bigl(1-\frac23x\Bigr)^{1-j}=\sqrt{\eta/3}\,\frac{16}9\,\frac{x^2}{1-2x},
\]
and $\frac{16}{9\sqrt3}<\frac{16}{15}$. For $B^2$ we first collect terms of equal total degree:
\[
 B^2=\sum_{n\ge4}\frac{C_n\,\xi^n}{\Psi^2(\Psi+\tau\xi)^{n-2}},\qquad C_n=\sum_{j=2}^{n-2}b_{2j-1}b_{2n-2j-1}.
\]
By the Cauchy--Schwarz inequality and \eqref{sec4:area}, $|C_n|\le\eta/\sqrt{3(2n-5)}$, which is $\eta/3$ for $n=4$ and less than $\frac4{15}\eta$ for $n\ge5$. Bounding $\Psi^{-2}(\Psi+\tau\xi)^{2-n}$ by $(\frac43)^n(1-\frac23x)^{2-n}$ as before, the term $n=4$ gives the first part of $B_2$, and the geometric series over $n\ge5$ gives the second. Here \eqref{sec4:area} is applied once to each product $C_n$, not separately to each factor of $B\cdot B$.

(iv) In \eqref{sec4:hat} use $|\nu|\le\nu^+$, $2\tau\le1$, $\tau^2/\Psi\le\frac13$, $\tau/\Psi^2\le\frac89$, $|Q_0|\le\frac{16}3$, $|2\tau_1\nu|\le\frac43\nu^+$ and $y\le y_0$; the bound $\frac{20}9$ is the one shown before Lemma~\ref{lem:model}. Term by term, the numerators and denominators of $\hat T$ and of $\hat\Pi_o(iy)$ then satisfy \begin{align*} \Bigl|-4\tau\nu^3+\bigl(6+\tfrac{2\tau^2}\Psi\bigr)\nu^2+\tfrac{4\tau}{\Psi^2}\nu-Q_0(\nu^4+2\tau_1\nu^3)y^2\Bigr|&\le2(\nu^+)^3+\tfrac{20}3(\nu^+)^2+\tfrac{32}9\nu^+\\ &\qquad+\tfrac{16}3\bigl((\nu^+)^4+\tfrac43(\nu^+)^3\bigr)y_0^2,\\ \bigl|1-2\tau_1\nu y^2-(\nu^4+2\tau_1\nu^3)y^4\bigr|&\ge1-\tfrac43\nu^+y_0^2-\bigl((\nu^+)^4+\tfrac43(\nu^+)^3\bigr)y_0^4,\\ \bigl|1-\nu(\nu+2\tau_1)y^2\bigr|&\ge1-\min\bigl(\tfrac{20}9,(\nu^+)^2+\tfrac43\nu^+\bigr)y_0^2,\\ \bigl|1+\nu^2y^2\bigr|^2&\le\bigl(1+(\nu^+)^2y_0^2\bigr)^2, \end{align*} and $T^+$ and $\hat\Pi_-$ are the quotients of the right-hand sides. Since $\nu^+\le2$, the denominator of $T^+$ is at least $1-\frac83y_0^2-\frac{80}3y_0^4>\frac45$.
\end{proof}

\subsection{The first variation in the coefficients \texorpdfstring{$b_{2j-1}$}{b(2j-1)}}\label{sec4:first}
Replace $B$ by $\lambda B$ in \eqref{sec4:Pi}, $0\le\lambda\le1$. At $\lambda=1$ this is $f$; at $\lambda=0$ it is the comparison function. The intermediate functions need not be univalent: we use them only as formal power series. A dot denotes the derivative at $\lambda=0$. Then $\dot\Pi=-2NB/(1-\nu\xi)^3=\sum_{j\ge2}b_{2j-1}\Pi_j$ with
\[
 \Pi_j(\xi)=-\frac{2\,\xi^{j+1}(1+\tau_1\xi)^{2-j}}{\Psi^j(1-\nu\xi)^3},
\]
and correspondingly $\dot T=\sum_{j\ge2}b_{2j-1}T_j$, where $T_j=(\Upsilon_j-\hat T\,\Pi_{j,o})/\hat\Pi_o$, with $\Upsilon_j$ and $\Pi_{j,o}$ formed from $\Pi_j$ by the linear rules of Lemma~\ref{lem:Qformula} ($\pi_2$ kept fixed). Since $Q_0$ does not depend on the $b_{2j-1}$, \eqref{sec4:QDT} gives $T_j=-y^{-2}\,\partial Q_f(-\tau+iy,-\tau-iy)/\partial b_{2j-1}$ at $\lambda=0$, and differentiating the first formula for $Q_f(-\tau+\xi,-\tau-\xi)$ in the proof of Lemma~\ref{lem:Qformula}, at $\xi=iy$ and $\lambda=0$, gives the closed form used in Lemma~\ref{lem:firstvar}.

\begin{lemma}\label{lem:firstvar}
\begin{enumerate}
\item Let $\frac9{20}\le\tau<\frac12$, $|c|\le1$, and let $\Psi,\tau_1,y,\nu,\hat Q(\tau,c)$ be as in Lemma~\ref{lem:model}. Put $\xi=iy$, $\varkappa=2(1-\re c)$, $\hat\Pi(\xi)=\xi(1+\tau_1\xi)/(1-\nu\xi)^2$, and for $j\ge2$
\begin{gather*}
 \Pi_j(\xi)=-\frac{2\,\xi^{j+1}(1+\tau_1\xi)^{2-j}}{\Psi^j(1-\nu\xi)^3},\\
 T_j=-\frac1{y^2}\cdot\frac{(-\tau+\xi)\Pi_j'(\xi)+(\tau+\xi)\Pi_j'(-\xi)-\bigl(\hat Q(\tau,c)-1\bigr)\bigl(\Pi_j(\xi)-\Pi_j(-\xi)\bigr)}{\hat\Pi(\xi)-\hat\Pi(-\xi)} .
\end{gather*}
Then
\begin{equation}\label{sec4:finite}
 \sum_{j=2}^{5}\frac{|T_j|^2}{2j-1}\le20+130\,\varkappa .
\end{equation}
\item If moreover $0<y\le y_0$ and $|\nu|\le\nu^+\le2$, then $\bigl(\sum_{j\ge6}|T_j|^2/(2j-1)\bigr)^{1/2}\le N_6$, where
\[
 N_6=\frac{\mathfrak w[Z_6](y_0)+T^+\,\mathfrak h[Z_6](y_0)}{\hat\Pi_-},\qquad
 Z_6(x)=\frac{20}{33}\Bigl(\frac43\Bigr)^6\frac{x^7}{(1-\frac23x)^3(1-2x)(1-\nu^+x)^3}.
\]
\item Under the hypotheses of (ii), $|\dot T|\le\sqrt\eta\,\sqrt{20+N_6^2+130\varkappa}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The four functions $T_2,\dots,T_5$ are rational functions of $\tau$ and $c$: they are computed from $\Pi_j$ in the field of rational functions of $\tau,c$ extended by $\xi$ with $\xi^2=\tau^2-\frac14$ (that is, $\xi=iy$). Since $\hat Q$ does not involve $\xi$, the numerator and the denominator in (i) are odd in $\xi$, so each $T_j$ is even in $\xi$ and lies in the field of rational functions of $\tau,c$ itself. Recall the polynomial $\mathcal J(c)=\bigl(\Psi^2+(c-\tau)^2y^2\bigr)\bigl(\Psi^2-(c^2-\tau^2)y^2\bigr)$ of the proof of Lemma~\ref{lem:model}, $\Psi^4$ times the denominator of $\hat Q$ in \eqref{sec4:hat}, and put $\mathcal D_5=(4-7\tau^2)^4\,\mathcal J(c)^2$. Then each $T_j\mathcal D_5$, $2\le j\le5$, is a polynomial in $\tau$ and $c$ with rational coefficients: the factor $\mathcal J^2$ comes from the powers of $1-\nu\xi$ in $\Pi_j$ and from $\hat Q$ and $\hat\Pi_o$, and the factor $4-7\tau^2=4\Psi^2(1+\tau_1^2y^2)$ from the powers of $1+\tau_1\xi$. Since $4-7\tau^2\ge\frac94$ and, as shown before Lemma~\ref{lem:model}, $\mathcal J(c)\ne0$ near the closed disc, the $T_j$ are holomorphic in $c$ there. On $|c|=1$, with $c_1=\re c$ and $130\varkappa=260(1-c_1)$, inequality \eqref{sec4:finite} follows from the positivity of
\[
 \bigl[20+260(1-c_1)\bigr]\,|\mathcal D_5|^2-\sum_{j=2}^5\frac{|T_j\mathcal D_5|^2}{2j-1},
\]
written as a polynomial in $(\tau,c_1)$ as in the proof of Lemma~\ref{lem:model}. It has degree $40$ in $\tau$ and $9$ in $c_1$, and after the substitution used there all its $410$ coefficients, computed exactly in \cite{Repo}, are positive. Inside the disc, $\sum_{j=2}^5|T_j|^2/(2j-1)$ is subharmonic in $c$ and $20+260(1-\re c)$ is harmonic, so \eqref{sec4:finite} extends from the circle to the disc.

For $j\ge6$ we bound each $\Pi_j$ directly. Since $(1+\tau_1\xi)^{-1}\ll(1-\frac23x)^{-1}$, $\Psi^{-j}\le(\frac43)^j$ and $(1-\nu\xi)^{-3}\ll(1-\nu^+x)^{-3}$, we have $\Pi_j\ll Z^{(j)}$, where $Z^{(j)}(x)=2(\frac43)^jx^{j+1}(1-\frac23x)^{2-j}(1-\nu^+x)^{-3}$. Lemma~\ref{lem:majorants}(i), applied to $\Pi_j$, and Lemma~\ref{lem:majorants}(iv) give $|T_j|\le\bigl(\mathfrak w[Z^{(j)}](y_0)+T^+\,\mathfrak h[Z^{(j)}](y_0)\bigr)/\hat\Pi_-$. Now $1/\sqrt{2j-1}\le\frac{10}{33}$ for $j\ge6$, and summing the geometric series gives $\frac{10}{33}\sum_{j\ge6}Z^{(j)}=Z_6$. Since $\mathfrak h$ and $\mathfrak w$ are linear in $Z$ and all these series have nonnegative coefficients, adding the bounds over $j\ge6$ gives $\sum_{j\ge6}|T_j|/\sqrt{2j-1}\le N_6$. The $\ell^2$ norm is at most this $\ell^1$ norm. Finally, by the Cauchy--Schwarz inequality and \eqref{sec4:area},
\[
 |\dot T|\le\Bigl(\sum_{j\ge2}(2j-1)|b_{2j-1}|^2\Bigr)^{1/2}\Bigl(\sum_{j\ge2}\frac{|T_j|^2}{2j-1}\Bigr)^{1/2}\le\sqrt\eta\,\bigl(20+130\varkappa+N_6^2\bigr)^{1/2}. \qedhere
\]
\end{proof}

\subsection{The second-order remainder}\label{sec4:second} The next lemma bounds the last term in the estimate at the start of Section~\ref{sec4:majorants}, the part $T-\hat T-\dot T$ of order at least two in the coefficients $b_{2j-1}$.

\begin{lemma}\label{lem:second}
Let $\frac9{20}\le\tau\le\frac12$, $0<y\le y_0$, and suppose $|\nu|\le\nu^+\le2$, $\eta\le\eta^+\le1$ and $(20+N_6^2+130\varkappa)^{1/2}\le n^+$. Put $\mathcal Y(x)=1-\nu^+x-\sqrt{\eta^+}\,B_1(x)$, $N_+(x)=x(1+\frac23x)$ and
\[
 Z_1=N_+B_1\Bigl[\frac1{(1-\nu^+x)^2\mathcal Y}+\frac1{(1-\nu^+x)\mathcal Y^2}\Bigr],\qquad
 Z_2=N_+B_2\Bigl[\frac2{(1-\nu^+x)^3\mathcal Y}+\frac1{(1-\nu^+x)^2\mathcal Y^2}\Bigr].
\]
Then $|\Pi_o(iy)|\ge\Pi_-=\max\bigl(1-\varsigma(y_0),\ \hat\Pi_--\sqrt{\eta^+}\,\mathfrak h[Z_1](y_0)\bigr)$, and if $\Pi_->0$,
\[
 |T-\hat T-\dot T|\le\eta\,\Lambda,\qquad
 \Lambda=\frac{\mathfrak w[Z_2](y_0)+T^+\,\mathfrak h[Z_2](y_0)+n^+\,\mathfrak h[Z_1](y_0)}{\Pi_-}.
\]
\end{lemma}

\begin{proof}
Since $\nu^+\le2$ and $\eta^+\le1$, $\mathcal Y(\frac14)\ge\frac12-\frac2{15}>0$; as $1-\mathcal Y$ has nonnegative coefficients, $1/\mathcal Y$ and hence $Z_1,Z_2$ converge for $|x|\le\frac14$. Expand $(1-\nu\xi+B)^{-2}$ in powers of $B$:
\[
 \Pi-\hat\Pi=N\sum_{n\ge1}(-1)^n(n+1)\frac{B^n}{(1-\nu\xi)^{n+2}},\qquad
 \Pi-\hat\Pi-\dot\Pi=N\sum_{n\ge2}(-1)^n(n+1)\frac{B^n}{(1-\nu\xi)^{n+2}} .
\]
In the first sum bound one factor $B$ by $\sqrt\eta\,B_1$ and the others by $\sqrt{\eta^+}B_1$; in the second, bound $B^2$ by $\eta B_2$ first, and the other factors by $\sqrt{\eta^+}B_1$ (Lemma~\ref{lem:majorants}(iii)). With $N\ll N_+$ and $(1-\nu\xi)^{-1}\ll(1-\nu^+x)^{-1}$, the two sums
\[
 \sum_{m\ge0}(m+2)q^m=\frac1{1-q}+\frac1{(1-q)^2},\quad \sum_{m\ge0}(m+3)q^m=\frac2{1-q}+\frac1{(1-q)^2}\quad\text{at }q=\sqrt{\eta^+}B_1/(1-\nu^+x)
\]
give $\Pi-\hat\Pi\ll\sqrt\eta\,Z_1$ and $\Pi-\hat\Pi-\dot\Pi\ll\eta\,Z_2$. By Lemma~\ref{lem:majorants}(i), $|\Pi_o-\hat\Pi_o|\le\sqrt\eta\,\mathfrak h[Z_1](y)$, which with Lemma~\ref{lem:majorants}(ii),(iv) gives the lower bound $\Pi_-$; here $\varsigma$ and $\mathfrak h[Z_1]$ increase with $y$, and Lemma~\ref{lem:majorants}(iv) holds for every $y\le y_0$. Write $\Upsilon=\hat\Upsilon+\dot\Upsilon+R_\Upsilon$ and $\Pi_o=\hat\Pi_o+\dot\Pi_o+R_\Pi$. Since $\dot T=(\dot\Upsilon-\hat T\dot\Pi_o)/\hat\Pi_o$, a direct computation gives the identity
\[
 T-\hat T-\dot T=\frac{R_\Upsilon-\hat T R_\Pi-\dot T\,(\Pi_o-\hat\Pi_o)}{\Pi_o} .
\]
Here $|R_\Upsilon|\le\eta\,\mathfrak w[Z_2](y)$ and $|R_\Pi|\le\eta\,\mathfrak h[Z_2](y)$ by Lemma~\ref{lem:majorants}(i), $|\hat T|\le T^+$ by Lemma~\ref{lem:majorants}(iv), $|\dot T|\le\sqrt\eta\,n^+$ by Lemma~\ref{lem:firstvar}(iii), and $|\Pi_o-\hat\Pi_o|\le\sqrt\eta\,\mathfrak h[Z_1](y)$. Inserting these bounds into the identity, with $|\Pi_o(iy)|\ge\Pi_->0$, gives $|T-\hat T-\dot T|\le\eta\bigl(\mathfrak w[Z_2](y)+T^+\mathfrak h[Z_2](y)+n^+\mathfrak h[Z_1](y)\bigr)/\Pi_-$, which is at most $\eta\,\Lambda$ because $\mathfrak h[Z]$ and $\mathfrak w[Z]$ increase with $y$ and $y\le y_0$.
\end{proof}

\subsection{The cells and the proof of Proposition~\ref{prop:near}}\label{sec4:cells}
The caps $\nu^+$ and $\eta^+$ of Lemmas~\ref{lem:firstvar} and~\ref{lem:second} can be chosen in terms of $\rho$ alone.

\begin{lemma}\label{lem:nucap}
Let $\frac9{20}\le\tau\le\frac12$, $\varkappa >0$ and $\rho\ge\rho_-$. Then $|\nu|\le\max\bigl(\frac{20}{29},\,2-\frac83\rho_-\bigr)$ and $\eta\le4\rho(1-\rho)$.
\end{lemma}

\begin{proof}
By \eqref{sec4:rho}, $|c-\tau|\le|\rho-\tau|+1-\rho$, which is $1-\tau$ if $\rho\ge\tau$ and $1+\tau-2\rho\le1+\tau-2\rho_-$ if $\rho\le\tau$. So $|\nu|\le\max\bigl(1/(1+\tau),\,(1+\tau-2\rho_-)/(1-\tau^2)\bigr)$. The first term decreases in $\tau$ and is at most $\frac{20}{29}$; the second increases in $\tau$, since the numerator of its derivative is $(1-\tau)^2+4\tau(1-\rho_-)\ge0$, and is at most $2-\frac83\rho_-$. Finally $\eta=\rho \varkappa\le4\rho(1-\rho)$ by \eqref{sec4:rho}.
\end{proof}

We divide $[0,1]$ into the $256$ cells $[\frac i{256},\frac{i+1}{256}]$, $0\le i\le255$. The next lemma states in full what is computed on these cells, with the quantities of Lemmas~\ref{lem:majorants}--\ref{lem:second} taken at the caps of each cell.

\begin{lemma}\label{lem:cells}
Let $y_0=\frac{17}{80}$. For real $x$ let $N_+(x)=x\bigl(1+\tfrac23x\bigr)$ and
\[
 B_1(x)=\frac{16}{15}\,\frac{x^2}{1-2x},\qquad
 B_2(x)=\frac{256}{243}\,\frac{x^4}{(1-\frac23x)^2}+\frac{4096}{3645}\,\frac{x^5}{(1-\frac23x)^2(1-2x)},
\]
let $\varsigma=\frac{16y_0^2}{3(1-4y_0^2)^2}+\frac{4y_0^2}{1-4y_0^2}$, and for a rational function $Z$ with odd and even parts $Z_{\mathrm{odd}}(x)=\frac12(Z(x)-Z(-x))$ and $Z_{\mathrm{even}}(x)=\frac12(Z(x)+Z(-x))$ let
\[
 \mathfrak h[Z]=\frac{Z_{\mathrm{odd}}(y_0)}{y_0},\qquad
 \mathfrak w[Z]=\frac{y_0Z_{\mathrm{odd}}'(y_0)+\frac73Z_{\mathrm{odd}}(y_0)}{y_0^3}+\frac{Z_{\mathrm{even}}'(y_0)}{2y_0^3}.
\]
For $0\le\rho_-<\rho_+\le1$ define, in this order,\allowdisplaybreaks
\begin{gather*}
 \nu^+=\max\bigl(\tfrac{20}{29},\,2-\tfrac83\rho_-\bigr),\qquad
 \eta^+=\min\Bigl(1,\,4\max_{\rho_-\le\rho\le\rho_+}\rho(1-\rho)\Bigr),\qquad
 \varkappa^+=4(1-\rho_-),\\
 T^+=\frac{2(\nu^+)^3+\frac{20}3(\nu^+)^2+\frac{32}9\nu^++\frac{16}3\bigl((\nu^+)^4+\frac43(\nu^+)^3\bigr)y_0^2}{1-\frac43\nu^+y_0^2-\bigl((\nu^+)^4+\frac43(\nu^+)^3\bigr)y_0^4},\\
 \hat\Pi_-=\frac{1-\min\bigl(\frac{20}9,(\nu^+)^2+\frac43\nu^+\bigr)y_0^2}{\bigl(1+(\nu^+)^2y_0^2\bigr)^2},\\
 Z_6(x)=\frac{20}{33}\Bigl(\frac43\Bigr)^6\frac{x^7}{(1-\frac23x)^3(1-2x)(1-\nu^+x)^3},\qquad
 N_6=\frac{\mathfrak w[Z_6]+T^+\,\mathfrak h[Z_6]}{\hat\Pi_-},\\
 \mathcal Y(x)=1-\nu^+x-\sqrt{\eta^+}\,B_1(x),\\
 Z_1=N_+B_1\Bigl[\frac1{(1-\nu^+x)^2\mathcal Y}+\frac1{(1-\nu^+x)\mathcal Y^2}\Bigr],\qquad
 Z_2=N_+B_2\Bigl[\frac2{(1-\nu^+x)^3\mathcal Y}+\frac1{(1-\nu^+x)^2\mathcal Y^2}\Bigr],\\
 \Pi_-=\max\bigl(1-\varsigma,\ \hat\Pi_--\sqrt{\eta^+}\,\mathfrak h[Z_1]\bigr),\qquad n^+=\bigl(20+N_6^2+130\varkappa^+\bigr)^{1/2},\\
 \Lambda=\frac{\mathfrak w[Z_2]+T^+\,\mathfrak h[Z_2]+n^+\,\mathfrak h[Z_1]}{\Pi_-},\\
 \delta=\frac{1}{y_0^2}\Bigl(\frac{22}{25}+\frac{21}{100}\rho_-\Bigr)-\rho_+\Lambda .
\end{gather*}
Then for each of the $256$ intervals $[\rho_-,\rho_+]=[\frac i{256},\frac{i+1}{256}]$, $0\le i\le255$: the functions $1-\nu^+x$ and $\mathcal Y$ are positive at $x=\pm y_0$, $\Pi_->0$, and for every $\varkappa\in[0,\varkappa^+]$
\[
 \tfrac{293}{540}+\delta\,\varkappa>0\qquad\text{and}\qquad\bigl(\tfrac{293}{540}+\delta\,\varkappa\bigr)^2-\rho_+\,\varkappa\,(20+N_6^2+130\varkappa)>0 .
\]
\end{lemma}

The numbers in Lemma~\ref{lem:cells} are the caps of Lemmas~\ref{lem:firstvar} and~\ref{lem:second} for a cell, with $m(\rho_-)=\frac{22}{25}+\frac{21}{100}\rho_-$; by Lemma~\ref{lem:nucap} and \eqref{sec4:rho}, they are valid for every $f$ whose $\rho$ lies in the cell.

\begin{proof}
This is a finite computation in exact rational arithmetic. We replace each of the square roots $\sqrt{\eta^+}$ and $n^+$ by a rational upper bound; every quantity above moves in the unfavourable direction when a square root is increased, so this proves a slightly stronger statement. For each cell we compute the coefficients of $Z_1$, $Z_2$ and $Z_6$ up to degree $96$ by exact recurrences, bound the rest of each series by Cauchy's estimate on the circle $|x|=\frac14$, and so obtain rational upper bounds for $\mathfrak h[Z]$ and $\mathfrak w[Z]$. We then form $T^+$, $\hat\Pi_-$, $\Pi_-$, $N_6$, $\Lambda$ and $\delta$, and check the two inequalities on the whole interval $[0,\varkappa^+]$: the affine one at both endpoints, and the quadratic one at both endpoints and, when it is convex with its vertex inside the interval, at the vertex. These finitely many checks cover every $\varkappa\in[0,\varkappa^+]$, not only sample points, and both inequalities hold in all $256$ cells. Over all cells and all $\varkappa\in[0,\varkappa^+]$, the smallest value of the quadratic left side $(\frac{293}{540}+\delta \varkappa)^2-\rho_+\varkappa (20+N_6^2+130\varkappa)$, with these upper bounds for $\mathfrak h[Z]$ and $\mathfrak w[Z]$, is about $0.1557$, in the cell $[\frac{227}{256},\frac{228}{256}]$. The computation is in \cite{Repo}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:near}]
We prove \eqref{sec4:goal}. Let $f\in\cS$ and $0<y\le y_0$. If $\varkappa=0$, then $f_{-\tau}=k$, so $Q_f(-\tau+iy,-\tau-iy)=Q_k\ge\frac{16}{27}y^2$ by \eqref{eq:Qk}. Let $\varkappa >0$, and choose a cell with $\rho_-\le\rho\le\rho_+$; then $\varkappa\le4(1-\rho)\le \varkappa^+$, and by Lemma~\ref{lem:nucap} the caps of the cell are valid. By \eqref{sec4:diff} and Lemmas~\ref{lem:model}, \ref{lem:firstvar} and~\ref{lem:second},
\[
 \re Q_f\ge\re\hat Q-y^2|\dot T|-y^2|T-\hat T-\dot T|
 \ge\tfrac{16}{27}y^2+\varkappa\,m(\rho)-y^2\sqrt{\rho \varkappa\,(20+N_6^2+130\varkappa)}-y^2\rho \varkappa\,\Lambda ,
\]
where we used $\eta=\rho \varkappa $. Divide by $y^2$, and use $y\le y_0$, $\rho_-\le\rho\le\rho_+$, $\Lambda\ge0$ (the series in $\Lambda$ have nonnegative coefficients, $T^+,n^+\ge0$ and $\Pi_->0$) and the monotonicity of $m$:
\[
 \frac{\re Q_f}{y^2}-\frac1{20}\ge\frac{293}{540}+\delta\,\varkappa-\sqrt{\rho_+\varkappa\,(20+N_6^2+130\varkappa)} ,
\]
since $\frac{16}{27}-\frac1{20}=\frac{293}{540}$. By Lemma~\ref{lem:cells} the right-hand side is positive: the first inequality there says that $\frac{293}{540}+\delta \varkappa $ is positive, and the second that its square exceeds the square of the root. Hence $\re Q_f>y^2/20$, which is \eqref{sec4:goal}.
\end{proof}

\iflong
Appendix~\ref{app:near} shows how the polynomials of Lemmas~\ref{lem:model} and~\ref{lem:firstvar} are formed, and gives the formulas the computation evaluates and the data of the cell where the computed margin is smallest.
\fi

\section{The quotient through the odd Grunsky block}\label{sec:grunskyq}

Fix $\theta\in(0,\pi]$, let $z=z_\theta=\frac12e^{i\theta/2}$ and $w=\bar z$ as in \eqref{eq:ztheta}, and let
\[
 s=2^{-1/2}e^{i\theta/4},\qquad t=\bar s ,
\]
so that $s^2=z$ and $t^2=w$. For $f\in\cS$ write $p=p(z)$ and $q=p(w)$. This section expresses $Q_f(z,w)$ as an explicit entire function of three complex numbers, the entries of a $2\times2$ complex symmetric matrix of norm at most $1$, and then shows that it suffices to understand this function on a three-parameter family of symmetric unitary matrices.

\subsection{An exact formula}
The coefficients of $a(s)$ have phases $n\theta/4$, so $a(t)=\overline{a(s)}$. Write $a(s)=u+iv$ with real vectors $u,v\in\ell^2$, so that $a(t)=u-iv$. By Lemma~\ref{lem:split}, $\log p$, $\log q$ and $a(s)^\T Oa(t)$ depend on the odd block $O$ only through the numbers $u^\T Ou$, $v^\T Ov$ and $u^\T Ov$. The vectors $u$ and $v$ are linearly independent over $\R$, because the first two coordinates of $a(s)$ have phases $\theta/4$ and $3\theta/4$, which differ by $\theta/2\in(0,\pi/2]$. Let $V$ be the real matrix whose two orthonormal columns are obtained from $u,v$ by the Gram--Schmidt process, and write $u=V\tilde u$ and $v=V\tilde v$ with $\tilde u=(l_{11},0)^\T$ and $\tilde v=(l_{21},l_{22})^\T$. Then
\[
 O_2=V^\T OV
\]
is a complex symmetric $2\times2$ matrix with $\|O_2\|\le\|O\|\le1$, and $u^\T Ou=\tilde u^\T O_2\tilde u$; similarly $v^\T Ov=\tilde v^\T O_2\tilde v$ and $u^\T Ov=\tilde u^\T O_2\tilde v$. The coordinates $l_{ij}$ depend only on $\theta$: by \eqref{eq:gram}, with $A_o=\artanh\frac12$ and $Z_o=\artanh z$,
\[
 u^\T u=\tfrac12(A_o+\re Z_o),\qquad v^\T v=\tfrac12(A_o-\re Z_o),\qquad u^\T v=\tfrac12\im Z_o .
\]
For every complex symmetric $2\times2$ matrix $M$ define
\[
 m_{uu}=\tilde u^\T M\tilde u,\qquad m_{vv}=\tilde v^\T M\tilde v,\qquad m_{uv}=\tilde u^\T M\tilde v,
\]
\[
 \ell_1=2(m_{uu}-m_{vv})+4i\,m_{uv},\qquad \ell_2=2(m_{uu}-m_{vv})-4i\,m_{uv},\qquad m_+=m_{uu}+m_{vv},
\]
all of them linear in $M$, and
\[
 \chi=i\tan(\theta/4)\,e^{2m_+},\qquad
 \Qrel(M)=1+\frac{e^{\ell_1}+e^{\ell_2}}2+\frac{(e^{\ell_1}-e^{\ell_2})(\chi+\chi^{-1})}4 .
\]
Since $\tan(\theta/4)>0$, $\chi$ never vanishes, and $\Qrel$ is an entire function of the three entries of $M$.

\begin{proposition}\label{prop:qrel}
For every $f\in\cS$ and $\theta\in(0,\pi]$, $Q_f(z_\theta,\overline{z_\theta})=\Qrel(O_2)$.
\end{proposition}

\begin{proof}
Put $M=O_2$. Expanding $a(s)=u+iv$ and $a(t)=u-iv$ gives $a(s)^\T Oa(s)=m_{uu}-m_{vv}+2i\,m_{uv}$, $a(t)^\T Oa(t)=m_{uu}-m_{vv}-2i\,m_{uv}$ and $a(s)^\T Oa(t)=m_+$. By Lemma~\ref{lem:split}(iii), $p=e^{\ell_1}$ and $q=e^{\ell_2}$. By Lemma~\ref{lem:split}(i), and since $(s-t)/(s+t)=i\tan(\theta/4)$,
\[
 \frac{h(s)-h(t)}{h(s)+h(t)}=i\tan(\theta/4)\,e^{2m_+}=\chi .
\]
(Here $h(s)+h(t)\ne0$, because $h$ is odd and injective and $t\ne-s$.) Let $\varrho=h(s)/h(t)=(1+\chi)/(1-\chi)$; then $f(z)/f(w)=\varrho^2$, and since $zf'(z)=pf(z)$ and $wf'(w)=qf(w)$,
\[
 Q_f(z,w)=1+\frac{p\varrho^2-q}{\varrho^2-1}=1+\frac{p(1+\chi)^2-q(1-\chi)^2}{4\chi}=1+\frac{p+q}2+\frac{(p-q)(\chi+\chi^{-1})}4 .\qedhere
\]
\end{proof}

Proposition~\ref{prop:qrel} replaces the unknown function $f$ by an unknown matrix $O_2$, about which this section uses only $\|O_2\|\le1$. Let
\[
 \mathcal B=\{M\in\C^{2\times2}:M=M^\T,\ \|M\|\le1\}.
\]
If, for a given $\theta$, $\re\Qrel>0$ on $\mathcal B$, then $\re Q_f(z_\theta,\overline{z_\theta})>0$ for every $f\in\cS$. This is a relaxation: not every $M\in\mathcal B$ comes from a univalent function, and $\re\Qrel$ can take negative values on $\mathcal B$ (Remark~\ref{rem:relaxation} gives an example at $\theta=60^\circ$). Section~\ref{sec:middle} strengthens the relaxation with information from the even block $E$.

\subsection{Reduction to symmetric unitary matrices}
The ball $\mathcal B$ has real dimension $6$. The next proposition shows that the real part of a function holomorphic near $\mathcal B$ attains its minimum over $\mathcal B$ at a symmetric unitary matrix; these matrices form a set of real dimension $3$.

\begin{proposition}\label{prop:unitary}
Let $\Phi$ be holomorphic on a neighbourhood of $\mathcal B$ in the space $\C^3$ of complex symmetric $2\times2$ matrices. Then the minimum of $\re\Phi$ over $\mathcal B$ is attained at a symmetric unitary matrix.
\end{proposition}

\begin{proof}
Let $M_0\in\mathcal B$ be a point where $\re\Phi$ attains its minimum over the compact set $\mathcal B$. By Takagi's factorization \cite{Tak25}, \cite[Corollary~4.4.4]{HJ13}, $M_0=\mathcal U\operatorname{diag}(\sigma_1,\sigma_2)\mathcal U^\T$ with $\mathcal U$ unitary and $0\le\sigma_j\le\|M_0\|\le1$. For $\zeta=(\zeta_1,\zeta_2)$ the matrix $\mathcal U\operatorname{diag}(\zeta_1,\zeta_2)\mathcal U^\T$ is symmetric of norm $\max|\zeta_j|$, so $\phi(\zeta)=\Phi(\mathcal U\operatorname{diag}(\zeta_1,\zeta_2)\mathcal U^\T)$ is holomorphic on a neighbourhood of the closed bidisc $|\zeta_1|,|\zeta_2|\le1$, and $\re\phi\ge\re\Phi(M_0)=\re\phi(\sigma_1,\sigma_2)$ there. The function $\zeta_1\mapsto\re\phi(\zeta_1,\sigma_2)$ is harmonic, so by the minimum principle it takes the value $\re\phi(\sigma_1,\sigma_2)$ at some $\zeta_1$ with $|\zeta_1|=1$; repeating this in the second variable gives $\zeta$ with $|\zeta_1|=|\zeta_2|=1$ and $\re\phi(\zeta)=\re\Phi(M_0)$. The matrix $\mathcal U\operatorname{diag}(\zeta_1,\zeta_2)\mathcal U^\T$ is symmetric and unitary.
\end{proof}

\begin{lemma}\label{lem:chart}
Every symmetric unitary $2\times2$ matrix is of the form
\[
 M(\alpha,\psi,\omega)=e^{i\psi}\begin{pmatrix}e^{i\omega}\cos\alpha& i\sin\alpha\\ i\sin\alpha& e^{-i\omega}\cos\alpha\end{pmatrix}
\]
with $\alpha\in[0,\pi/2]$ and $\psi,\omega\in[-\pi,\pi]$. Moreover $\overline{M(\alpha,\psi,\omega)}=M(\alpha,\pi-\psi,\pi-\omega)$.
\end{lemma}

\begin{proof}
Each $M(\alpha,\psi,\omega)$ is symmetric, and a direct check shows that its rows are orthonormal. Conversely, let $\begin{psmallmatrix}a&b\\b&d\end{psmallmatrix}$ be symmetric and unitary. Then $|a|^2+|b|^2=|b|^2+|d|^2=1$ and $a\bar b+b\bar d=0$, so $|a|=|d|=\cos\alpha$ and $|b|=\sin\alpha$ for some $\alpha\in[0,\pi/2]$. If $0<\alpha<\pi/2$, choose $\psi$ with $b=ie^{i\psi}\sin\alpha$ and then $\omega$ with $a=e^{i(\psi+\omega)}\cos\alpha$; the relation $a\bar b=-b\bar d$ then forces $d=e^{i(\psi-\omega)}\cos\alpha$. If $\alpha=0$, then $b=0$ and $a,d$ are unimodular, and $\psi=\frac12(\arg a+\arg d)$, $\omega=\frac12(\arg a-\arg d)$ work. If $\alpha=\pi/2$, then $a=d=0$ and $b=ie^{i\psi}$ for some $\psi$. All angles may be reduced modulo $2\pi$ into $[-\pi,\pi]$. The last statement is a direct computation: both sides equal
\[
 e^{-i\psi}\begin{pmatrix}e^{-i\omega}\cos\alpha&-i\sin\alpha\\-i\sin\alpha&e^{i\omega}\cos\alpha\end{pmatrix}. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:half}
Let $\Phi$ be a function on $\mathcal B$ with $\Phi(\overline M)=\overline{\Phi(M)}$. Then the values of $\re\Phi$ on all symmetric unitary matrices are its values on the half chart
\[
 \mathcal H=\{M(\alpha,\psi,\omega):\ 0\le\alpha\le\pi/2,\ -\pi/2\le\psi\le\pi/2,\ -\pi\le\omega\le\pi\}.
\]
The function $\Qrel$ has this symmetry for every $\theta\in(0,\pi]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:chart}, conjugation sends $M(\alpha,\psi,\omega)$ to $M(\alpha,\pi-\psi,\pi-\omega)$, and it does not change $\re\Phi$. If $\psi\in(\pi/2,\pi]$ then $\pi-\psi\in[0,\pi/2)$; if $\psi\in[-\pi,-\pi/2)$ then $\pi-\psi$ is congruent modulo $2\pi$ to a number in $(-\pi/2,0]$. In both cases the conjugate matrix lies in $\mathcal H$ after reducing the angles modulo $2\pi$. For $\Qrel$: the vectors $\tilde u,\tilde v$ are real, so $m_{uu},m_{vv},m_{uv},m_+$ are conjugated when $M$ is, $\ell_1(\overline M)=\overline{\ell_2(M)}$, $\ell_2(\overline M)=\overline{\ell_1(M)}$ and $\chi(\overline M)=-\overline{\chi(M)}$. Substituting these into the formula for $\Qrel$ gives $\Qrel(\overline M)=\overline{\Qrel(M)}$.
\end{proof}

\begin{corollary}\label{cor:chart}
Let $\Phi$ be holomorphic on a neighbourhood of $\mathcal B$ with $\Phi(\overline M)=\overline{\Phi(M)}$. If $\re\Phi(M(\alpha,\psi,\omega))>0$ for all $(\alpha,\psi,\omega)\in[0,\pi/2]\times[-\pi/2,\pi/2]\times[-\pi,\pi]$, then $\re\Phi>0$ on $\mathcal B$.
\end{corollary}

\begin{proof}
Combine Proposition~\ref{prop:unitary}, Lemma~\ref{lem:chart} and Lemma~\ref{lem:half}.
\end{proof}

\begin{remark}\label{rem:relaxation}
The relaxation by $\Qrel$ alone can fail below $90^\circ$. For example, at $\theta=60^\circ$ the real symmetric unitary matrix $M=\begin{psmallmatrix}-\cos\alpha&-\sin\alpha\\ -\sin\alpha&\cos\alpha\end{psmallmatrix}$ with $\alpha=0.535$ gives $\re\Qrel(M)\approx-0.078$. This is why Section~\ref{sec:middle} uses $\Qrel$ alone only for $90^\circ\le\theta\le135^\circ$, and adds information from the even block below $90^\circ$.
\end{remark}

\section{Large angles: \texorpdfstring{$135^\circ\le\theta\le180^\circ$}{135 to 180 degrees}}\label{sec:far}

\begin{proposition}\label{prop:far}
For every $f\in\cS$ and every $\theta\in[135^\circ,180^\circ]$, $\re Q_f(z_\theta,\overline{z_\theta})>\frac1{2000}$.
\end{proposition}

The proof splits $Q_f=(p+q)+R_f$, where $p=p(z)$, $q=p(w)$ and $R_f=Q_f(z,w)-p-q$, and bounds the two parts separately: $\re(p+q)>\frac{277}{400}$ and $|R_f|<\frac{173}{250}$. Since $\frac{277}{400}-\frac{173}{250}=\frac1{2000}$, this proves the proposition. Throughout, $z=z_\theta$, $w=\bar z$ and $s,t$ are as in Section~\ref{sec:grunskyq}, and $c_\theta=\cos(\theta/2)$, so that $0\le c_\theta\le\sin\frac\pi8<\frac{383}{1000}$ (since $\sin\frac\pi8=\frac12\sqrt{2-\sqrt2}=0.38268\ldots$).

\subsection{The sum \texorpdfstring{$p+q$}{p+q}}
Let $A_o=\artanh\frac12$ and $Z_o=\artanh z$ as in Section~\ref{sec:grunskyq}, with $\varphi=\arg Z_o$, and put
\[
 \sigma_\pm=\tfrac12\bigl(A_o\pm|Z_o|\bigr),\qquad L=2A_o=\log3,\qquad d=4\sqrt{\sigma_+\sigma_-}.
\]
The vector $e^{-i\varphi/2}a(s)$ has bilinear square $e^{-i\varphi}Z_o=|Z_o|$, which is real, so its real and imaginary parts are orthogonal, with squared norms $\sigma_+$ and $\sigma_-$ (both are nonzero, since $\re a(s)$ and $\im a(s)$ are linearly independent; see Section~\ref{sec:grunskyq}). In the corresponding real orthonormal basis of the plane spanned by $\re a(s)$ and $\im a(s)$,
\[
 a(s)=e^{i\varphi/2}\bigl(\sqrt{\sigma_+},\,i\sqrt{\sigma_-}\bigr),\qquad a(t)=\overline{a(s)},
\]
and the odd block $O$ compresses to a complex symmetric matrix $O'=(O'_{jk})$ with $\|O'\|\le1$. By Lemma~\ref{lem:split}(iii),
\[
 \log p=e^{i\varphi}(L\xi_1+id\,\xi_2),\qquad \log q=e^{-i\varphi}(L\xi_1-id\,\xi_2),\qquad \xi_1=\frac{2(\sigma_+O'_{11}-\sigma_-O'_{22})}L,\quad \xi_2=O'_{12}.
\]
The rows of $O'$ have norm at most $1$, so $|O'_{11}|,|O'_{22}|\le\sqrt{1-|O'_{12}|^2}$; since $2(\sigma_++\sigma_-)=L$, this gives $|\xi_1|^2+|\xi_2|^2\le1$. Taking half the sum and half the difference of the two logarithms,
\[
 \frac{p+q}2=e^{U_*}\cos V_*,\qquad U_*=L\cos\varphi\,\xi_1-d\sin\varphi\,\xi_2,\qquad V_*=L\sin\varphi\,\xi_1+d\cos\varphi\,\xi_2 .
\]
The real orthogonal change of the complex variables $(\xi_1,\xi_2)$ to $\zeta_1=(L\sin\varphi\,\xi_1+d\cos\varphi\,\xi_2)/b_1$ and $\zeta_2=(d\cos\varphi\,\xi_1-L\sin\varphi\,\xi_2)/b_1$, still with $|\zeta_1|^2+|\zeta_2|^2\le1$, gives $V_*=b_1\zeta_1$ and $U_*=b_2\zeta_1+b_3\zeta_2$, where
\[
 b_1^2=L^2\sin^2\varphi+d^2\cos^2\varphi,\qquad b_2=\frac{(L^2-d^2)\sin\varphi\cos\varphi}{b_1},\qquad b_3=\frac{Ld}{b_1}
\]
are nonnegative, and $b_1\le L=\log3<\pi/2$. Indeed, $d\le2(\sigma_++\sigma_-)=L$ (by the inequality between the arithmetic and geometric means), which gives $b_1\le L$ and $L^2-d^2\ge0$; and $0\le\varphi\le\frac\pi2$ on our range of $\theta$ (the point $z$ lies in the closed first quadrant), so $b_2\ge0$. The function $-\log\cos v$ has a Taylor series with nonnegative coefficients (integrate the series of $\tan v$), so $|\log\cos v|\le-\log\cos|v|$ for $|v|<\pi/2$. Therefore $\ell_+=U_*+\log\cos V_*$, which satisfies $\frac{p+q}2=e^{\ell_+}$, obeys
\begin{equation}\label{eq:Wbound}
 |\ell_+|\le b_2r_1+b_3\sqrt{1-r_1^2}-\log\cos(b_1r_1),\qquad r_1=|\zeta_1|\in[0,1].
\end{equation}

\begin{lemma}\label{lem:Wcert}
Let $L=\log3$. For $0\le c_\theta\le\frac{383}{1000}$ put $u_o=\frac12\artanh\frac{4c_\theta}5$, $v_o=\frac12\arctan\bigl(\frac43\sqrt{1-c_\theta^2}\bigr)$ and
\[
 b_1=\sqrt{L^2-4u_o^2},\qquad b_2=\frac{4u_ov_o}{b_1},\qquad b_3=\frac{L\sqrt{L^2-4u_o^2-4v_o^2}}{b_1}.
\]
Then $b_2r_1+b_3\sqrt{1-r_1^2}-\log\cos(b_1r_1)<\varpi=\frac{211}{200}$ for all $c_\theta\in[0,\frac{383}{1000}]$ and $r_1\in[0,1]$.
\end{lemma}

\begin{proof}
Here $u_o=\re Z_o$ and $v_o=\im Z_o$ (from $\artanh z=\frac12\log\frac{1+z}{1-z}$), and these $b_1,b_2,b_3$ are the numbers of \eqref{eq:Wbound}, since $d^2=L^2-4|Z_o|^2$ and $|Z_o|\cos\varphi=u_o$, $|Z_o|\sin\varphi=v_o$. The left side increases with $b_1,b_2,b_3$. The interval $0\le c_\theta\le\frac{383}{1000}$ is divided into eleven cells with rational endpoints; on each cell rational upper bounds $b_1^+,b_2^+,b_3^+$ are computed from rational enclosures of $\artanh$, $\arctan$ and square roots. Write $r_1=\cos\gamma$ with $\gamma\in[0,\frac\pi2]$, and put $y_1=\varpi-b_2^+\cos\gamma-b_3^+\sin\gamma$ and $y_2=b_1^+\cos\gamma$. On every cell $b_1^+<\frac65$ and $b_2^++b_3^+<\varpi$, so $y_1>0$ and $0\le y_2<\frac65<\frac\pi2$. The inequality $b_2^+r_1+b_3^+\sqrt{1-r_1^2}-\log\cos(b_1^+r_1)<\varpi$ says that $e^{y_1}\cos y_2>1$, and it follows from \[ \Bigl(\sum_{j=0}^{8}\frac{y_1^j}{j!}\Bigr)\Bigl(1-\frac{y_2^2}2+\frac{y_2^4}{24}-\frac{y_2^6}{720}\Bigr)>1. \] Indeed, $1\le\sum_{j=0}^{8}y_1^j/j!\le e^{y_1}$ because $y_1\ge0$, so the display forces the second factor to be positive; that factor is at most $\cos y_2$ (the alternating Taylor polynomial of degree $6$, for $|y_2|\le\frac65$); hence $e^{y_1}\cos y_2$ is at least the left side of the display. With $t_\gamma=\tan(\gamma/2)\in[0,1]$ we have $\cos\gamma=(1-t_\gamma^2)/(1+t_\gamma^2)$ and $\sin\gamma=2t_\gamma/(1+t_\gamma^2)$; multiplied by $(1+t_\gamma^2)^{14}$, the left side minus $1$ becomes an explicit polynomial in $t_\gamma$ of degree $28$\iflong{} (the polynomial $N_\gamma$ of Appendix~\ref{app:far})\fi, and the display says that it is positive on $[0,1]$. On each cell this polynomial has positive Bernstein coefficients on each of at most eight subintervals. All of this is exact rational arithmetic \cite{Repo}.
\end{proof}

On the disc $|\ell_+|\le \varpi$ the harmonic function $\re e^{\ell_+}$ takes its minimum on the circle $\ell_+=-\varpi e^{-i\gamma}$, where its value $g(\gamma)=e^{-\varpi\cos\gamma}\cos(\varpi\sin\gamma)$ has derivative $\varpi e^{-\varpi\cos\gamma}\sin(\gamma-\varpi\sin\gamma)$. Since $g$ is even, it suffices to take $0\le\gamma\le\pi$; there the critical points are $\gamma=0$, $\gamma=\pi$ and the root $\gamma_*\in(0,\pi)$ of $\gamma=\varpi\sin\gamma$ (there is only one, since $\gamma-\varpi\sin\gamma$ is strictly convex on $[0,\pi]$ and vanishes at $0$), with $g(\gamma_*)=\cos\gamma_*\,e^{-\varpi\cos\gamma_*}$. Since $\varpi\sin\frac{57}{100}<\frac{57}{100}$ we have $\gamma_*<\frac{57}{100}$, so $\cos\gamma_*>\cos\frac{57}{100}>\frac{21}{25}$. The function $r\mapsto re^{-\varpi r}$ has no interior minimum, so on $[\frac{21}{25},1]$ it is at least the smaller of $\frac{21}{25}e^{-21\varpi/25}$ and $e^{-\varpi}$, and both exceed $\frac{277}{800}$ (compare $e^{21\varpi/25}<\frac{672}{277}$ and $e^{\varpi}<\frac{800}{277}$, using the Taylor polynomial of degree $12$ with its geometric tail). Hence, by Lemma~\ref{lem:Wcert},
\begin{equation}\label{eq:psum}
 \re(p+q)=2\re e^{\ell_+}>\tfrac{277}{400}.
\end{equation}

\subsection{The remainder \texorpdfstring{$R_f$}{R\_f}}
Let $C(f)$ be the Grunsky matrix of $f$, $\alpha(z)=(z^n/\sqrt n)_{n\ge1}$ as in \eqref{eq:Kf}, and $\beta(z)=(\sqrt n\,z^n)_{n\ge1}$, so that $z\,\partial_z\alpha(z)=\beta(z)$.

\begin{lemma}\label{lem:Rf}
For $f\in\cS$ and distinct $z,w\in\D$, $Q_f(z,w)-p(z)-p(w)=\beta(z)^\T C(f)\alpha(w)+\beta(w)^\T C(f)\alpha(z)$.
\end{lemma}

\begin{proof}
Apply $z\partial_z$ and $w\partial_w$ to \eqref{eq:Kf}, using \eqref{eq:kernel}:
\begin{align*}
 \beta(z)^\T C(f)\alpha(w)&=\frac{zf'(z)}{f(z)-f(w)}-\frac z{z-w}-p(z)+1,\\
 \beta(w)^\T C(f)\alpha(z)&=-\frac{wf'(w)}{f(z)-f(w)}+\frac w{z-w}-p(w)+1 .
\end{align*}
The sum is $1+\frac{zf'(z)-wf'(w)}{f(z)-f(w)}-p(z)-p(w)$, since $\frac{-z+w}{z-w}+2=1$.
\end{proof}

Lemma~\ref{lem:Rf} is Barnard's identity \cite[(5)]{Bar78}, written in terms of the Grunsky matrix: the right side of Lemma~\ref{lem:Rf} is $\sum_{n,m\ge1}(n+m)\gamma_{nm}(f)z^nw^m$.

For our pair, $\alpha(w)=\overline{\alpha(z)}$ and $\beta(w)=\overline{\beta(z)}$. For a real phase $\epsilon$ write $e^{i\epsilon/2}\beta(z)=\beta_r+i\beta_i$ and $e^{i\epsilon/2}\alpha(z)=\alpha_r+i\alpha_i$ with real vectors. The phases cancel in Lemma~\ref{lem:Rf}, which becomes $R_f=2(\beta_r^\T C(f)\alpha_r+\beta_i^\T C(f)\alpha_i)$ for every $\epsilon$. We take $\epsilon=\pi-\theta$, which makes $e^{i\epsilon/2}z=\frac i2$ purely imaginary. By \eqref{eq:cauchy}
\[
 |R_f|\le2\bigl(\|\beta_r\|\|\alpha_r\|+\|\beta_i\|\|\alpha_i\|\bigr)=\sqrt{(U_R+A_R)(V_R+B_R)}+\sqrt{(U_R-A_R)(V_R-B_R)},
\]
where $U_R=\|\beta(z)\|^2=\frac49$, $V_R=\|\alpha(z)\|^2=\log\frac43$, $A_R=\re\bigl(e^{i\epsilon}\beta(z)^\T\beta(z)\bigr)$ and $B_R=\re\bigl(e^{i\epsilon}\alpha(z)^\T\alpha(z)\bigr)$. With $z^2=-\frac14e^{-i\epsilon}$ and the sums $\beta^\T\beta=z^2/(1-z^2)^2$ and $\alpha^\T\alpha=-\log(1-z^2)$, these are
\[
 A_R=\re\frac{-4}{(4+e^{-i\epsilon})^2},\qquad B_R=\re\bigl(-e^{i\epsilon}\log(1+\tfrac14e^{-i\epsilon})\bigr),
\]
elementary functions of $c_\theta$ (with $\cos\epsilon=1-2c_\theta^2$ and $\sin\epsilon=2c_\theta\sqrt{1-c_\theta^2}$).

\begin{lemma}\label{lem:Rcert}
Let $U_R=\frac49$ and $V_R=\log\frac43$. For $0\le c_\theta\le\frac{383}{1000}$ put $e^{-i\epsilon}=1-2c_\theta^2-2ic_\theta\sqrt{1-c_\theta^2}$ and
\[
 A_R=\re\frac{-4}{(4+e^{-i\epsilon})^2},\qquad B_R=\re\bigl(-e^{i\epsilon}\log(1+\tfrac14e^{-i\epsilon})\bigr).
\]
Then $\sqrt{(U_R+A_R)(V_R+B_R)}+\sqrt{(U_R-A_R)(V_R-B_R)}<\frac{173}{250}$ for all $c_\theta\in[0,\frac{383}{1000}]$.
\end{lemma}

\begin{proof}
The interval $0\le c_\theta\le\frac{383}{1000}$ is covered by $234$ cells; on each, rational interval enclosures of $A_R$ and $B_R$ (logarithms through $\log y=2\artanh\frac{y-1}{y+1}$, and the same enclosures of $\artanh$, $\arctan$ and square roots as before) give an upper bound for the left side below $\frac{173}{250}$. The largest of these upper bounds is $\frac{3459999249}{5\cdot10^9}=0.69199984\ldots$, below $\frac{173}{250}=0.692$ \cite{Repo}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:far}]
By \eqref{eq:psum} and Lemma~\ref{lem:Rcert}, $\re Q_f\ge\re(p+q)-|R_f|>\frac{277}{400}-\frac{173}{250}=\frac1{2000}$.
\end{proof}

At $c_\theta=0$ ($\theta=180^\circ$) the left side in Lemma~\ref{lem:Rcert} is about $0.6912$, close to the bound $\frac{173}{250}=0.692$.\iflong{} Appendix~\ref{app:far} gives the cells of Lemma~\ref{lem:Wcert}, the real form of the functions of Lemma~\ref{lem:Rcert} and the enclosures used; the $234$ cells of Lemma~\ref{lem:Rcert} are in \cite{Repo}.\fi

\section{Middle angles: \texorpdfstring{$50.3^\circ\le\theta\le135^\circ$}{50.3 to 135 degrees}}\label{sec:middle}

In this section $\theta\in(0,\pi]$, $z=z_\theta$, $w=\bar z$, $s$, $t$, $p$, $q$ and $O_2$ are as in Section~\ref{sec:grunskyq}. We prove:

\begin{proposition}\label{prop:middle}
For every $f\in\cS$ and every $\theta\in[50.3^\circ,135^\circ]$, $\re Q_f(z_\theta,\overline{z_\theta})>0$.
\end{proposition}

For $90^\circ\le\theta\le135^\circ$ the relaxation of Section~\ref{sec:grunskyq} suffices. For smaller angles it can fail (Remark~\ref{rem:relaxation} gives an example at $\theta=60^\circ$), and below $90^\circ$ we add a correction term built from the even block $E$ of the Grunsky matrix of $h$. Both cases end in the positivity of an explicit elementary function of four real variables on a compact box, which is verified with rigorous interval arithmetic.

\subsection{Two quantities controlled by the even block}
Let $b_e(s)=(\sqrt n\,s^n)_{n\ \mathrm{even}}$; it is $s\,\frac{d}{ds}a_e(s)$. For a complex symmetric $2\times2$ matrix $M$ let $\chi$, $m_{uv}$, $\ell_1$, $\ell_2$ be as in Section~\ref{sec:grunskyq}, and define
\begin{gather*}
 \Delta(M)=\frac{i\theta}2-\Log(1+\chi)+\Log(1-\chi),\qquad U(M)=\Delta(M)+4i\,m_{uv},\\
 R(M)=\Qrel(M)-e^{\ell_1}-e^{\ell_2},
\end{gather*}
where $\Log$ is the principal logarithm.

\begin{lemma}\label{lem:branches}
The functions $\Delta$, $U$ and $R$ are holomorphic on the neighbourhood $\{\|M\|<\pi/\log 9\}$ of $\mathcal B$, and $iU(\overline M)=\overline{iU(M)}$, $R(\overline M)=\overline{R(M)}$.
\end{lemma}

\begin{proof}
Only $\Delta$ needs an argument. With $\tilde u,\tilde v$ as in Section~\ref{sec:grunskyq}, $m_+=(\tilde u+i\tilde v)^\T M(\tilde u-i\tilde v)$ and $\|\tilde u\pm i\tilde v\|^2=\|a(s)\|^2=\artanh\frac12=\frac12\log3$, so $|m_+|\le\frac12\|M\|\log3$. For $\|M\|<\pi/\log9$ this gives $|2\im m_+|<\pi/2$, hence $\re e^{2m_+}>0$ and $\im\chi=\tan(\theta/4)\re e^{2m_+}>0$. So $1+\chi$ lies in the open upper half-plane and $1-\chi$ in the open lower half-plane, away from the cut of $\Log$. The symmetries follow from $\chi(\overline M)=-\overline{\chi(M)}$, from the fact that $m_{uu}$, $m_{vv}$ and $m_{uv}$ are conjugated when $M$ is, from $e^{\ell_1(\overline M)}=\overline{e^{\ell_2(M)}}$, and from Lemma~\ref{lem:half}.
\end{proof}

\begin{lemma}\label{lem:even}
Let $f\in\cS$ and $\theta\in(0,\pi]$, and let $E$ be the even block of the Grunsky matrix of $h$. Then
\begin{align}
 U(O_2)&=\bigl(a_e(s)-a_e(t)\bigr)^\T E\,\bigl(a_e(s)+a_e(t)\bigr),\label{eq:Ueven}\\
 R(O_2)&=b_e(s)^\T E\,a_e(t)+b_e(t)^\T E\,a_e(s).\label{eq:Reven}
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:split}(ii) with $t=s$, $2a_e(s)^\T Ea_e(s)=K_f(z,z)=\log f'(z)-2\log(f(z)/z)$, with the branches that vanish at $0$. Since $E$ is symmetric, the right side of \eqref{eq:Ueven} is $a_e(s)^\T Ea_e(s)-a_e(t)^\T Ea_e(t)$, and using $\log p=\log f'-\log(f/z)$ it equals
\[
 \tfrac12\bigl(\log p(z)-\log p(w)\bigr)+\Delta_f,\qquad \Delta_f=\log\frac{h(t)}t-\log\frac{h(s)}s .
\]
Here $\frac12(\log p-\log q)=\frac12(\ell_1-\ell_2)=4i\,m_{uv}$. It remains to show $\Delta_f=\Delta(O_2)$. Both have the same exponential, $e^{\Delta_f}=\frac st\cdot\frac{h(t)}{h(s)}=e^{i\theta/2}\frac{1-\chi}{1+\chi}=e^{\Delta(O_2)}$. By the proof of Lemma~\ref{lem:branches}, $\arg(1+\chi)\in(0,\pi)$ and $\arg(1-\chi)\in(-\pi,0)$, so the imaginary part of $\Log(1+\chi)-\Log(1-\chi)$ lies in $(0,2\pi)$ and is an argument of $\varrho=(1+\chi)/(1-\chi)$. Since $\im\varrho=2\im\chi/|1-\chi|^2>0$, this argument lies in $(0,\pi)$. Hence $\im\Delta(O_2)\in(\theta/2-\pi,\theta/2)\subset(-\pi,\pi)$. On the other hand, $|\log p(\zeta)|=2|a(\sigma)^\T Oa(\sigma)|\le2\artanh|\zeta|$ for $\zeta=\sigma^2\in\D$ by Lemma~\ref{lem:split}(iii) and \eqref{eq:cauchy}, so $|p(\zeta)-1|\le e^{2\artanh|\zeta|}-1=2|\zeta|/(1-|\zeta|)$. Integrating $\zeta\frac{d}{d\zeta}\log(f(\zeta)/\zeta)=p(\zeta)-1$ along the radius gives $|\log(f(\zeta)/\zeta)|\le-2\log(1-|\zeta|)$, which is $2\log2$ at $|\zeta|=\frac12$. Since $\log(h(s)/s)=\frac12\log(f(z)/z)$, we get $|\Delta_f|\le2\log2<\pi$. Two numbers with the same exponential and imaginary parts in $(-\pi,\pi)$ are equal.

For \eqref{eq:Reven}: the coordinates of index $2n$ of $a_e(s)$ and $b_e(s)$ are $\alpha(z)_n/\sqrt2$ and $\sqrt2\,\beta(z)_n$, and $E=C(f)$ by \eqref{eq:Kf}, so $b_e(s)^\T Ea_e(t)=\beta(z)^\T C(f)\alpha(w)$, and likewise with $s,t$ exchanged. By Lemma~\ref{lem:Rf} the right side of \eqref{eq:Reven} is $Q_f(z,w)-p-q$, which equals $R(O_2)$ by Proposition~\ref{prop:qrel}.
\end{proof}

\subsection{A bound from the Grunsky inequality}
Write $a_e(s)=u_e+iv_e$ and $b_e(s)=\beta_0+i\beta_1$ with real vectors $u_e,v_e,\beta_0,\beta_1$; since all coefficients are real multiples of $s^n$, $a_e(t)=u_e-iv_e$ and $b_e(t)=\beta_0-i\beta_1$. Expanding \eqref{eq:Ueven} and \eqref{eq:Reven} gives, for $f\in\cS$,
\begin{equation}\label{eq:UR}
 iU(O_2)=-4\,u_e^\T Ev_e,\qquad R(O_2)=2\bigl(\beta_0^\T Eu_e+\beta_1^\T Ev_e\bigr).
\end{equation}
Let $\mathcal W$ be the operator with columns $u_e,v_e,\beta_0,\beta_1$, and let $G(\theta)=\mathcal W^\T\mathcal W$ be their real $4\times4$ Gram matrix. With
\[
 S(a,c)=\frac12\begin{pmatrix}a+\re c&\im c\\ \im c&a-\re c\end{pmatrix},
\]
summing the geometric series as in \eqref{eq:gram} gives
\[
 G(\theta)=\begin{pmatrix}S(A_e,Z_e)&S(L_e,L_z)\\ S(L_e,L_z)&S(M_e,M_z)\end{pmatrix},\qquad
 \begin{aligned}
 A_e&=-\tfrac12\log\tfrac34, & Z_e&=-\tfrac12\log(1-z^2),\\
 L_e&=\tfrac13, & L_z&=z^2/(1-z^2),\\
 M_e&=\tfrac89, & M_z&=2z^2/(1-z^2)^2 .
 \end{aligned}
\]
For instance $\|b_e(s)\|^2=\sum_{m\ge1}2m\,4^{-m}=\frac89$ and $b_e(s)^\T b_e(s)=\sum_{m\ge1}2m\,z^{2m}=2z^2/(1-z^2)^2$.

\begin{lemma}\label{lem:cap}
Let $\lambda,\mu$ be real, let $J=\lambda J_1+\mu J_2$ with
\[
 J_1=\begin{pmatrix}0&-2&0&0\\-2&0&0&0\\0&0&0&0\\0&0&0&0\end{pmatrix},\qquad
 J_2=\begin{pmatrix}0&0&-1&0\\0&0&0&-1\\-1&0&0&0\\0&-1&0&0\end{pmatrix},
\]
let $P$ be a real symmetric positive definite $4\times4$ matrix, and put $K=\frac12(P+JP^{-1}J)$ and $C_P(\theta)=\tr\bigl(G(\theta)K\bigr)$. Then for every $f\in\cS$ and $\theta\in(0,\pi]$,
\[
 \bigl|\lambda\,iU(O_2)-\mu R(O_2)\bigr|\le C_P(\theta).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:UR}, $\lambda iU(O_2)-\mu R(O_2)=\sum_{j,k}J_{jk}\,\mathcal W_k^\T E\mathcal W_j=\tr(E\,\mathcal WJ\mathcal W^\T)$, where $\mathcal W_1,\dots,\mathcal W_4$ are the columns of $\mathcal W$. Put $\Xi_1=\mathcal WP^{1/2}$ and $\Xi_2=\mathcal WJP^{-1/2}$, so that $\Xi_1\Xi_2^\T=\mathcal WJ\mathcal W^\T$; their columns $x_j,y_j$ are real vectors in $\ell^2$. By \eqref{eq:cauchy} applied to $E$,
\[
 |\tr(E\,\Xi_1\Xi_2^\T)|=\Bigl|\sum_jy_j^\T Ex_j\Bigr|\le\sum_j\|x_j\|\,\|y_j\|\le\frac12\sum_j\bigl(\|x_j\|^2+\|y_j\|^2\bigr)=\frac12\tr\bigl(\Xi_1^\T\Xi_1+\Xi_2^\T\Xi_2\bigr),
\]
and $\Xi_1^\T\Xi_1+\Xi_2^\T\Xi_2=P^{1/2}GP^{1/2}+P^{-1/2}JGJP^{-1/2}$ has trace $\tr\bigl(G(P+JP^{-1}J)\bigr)=2C_P(\theta)$.
\end{proof}

Lemma~\ref{lem:cap} holds for all real $\lambda$, $\mu$ and all positive definite $P$; Lemma~\ref{lem:verified}(i) uses the following choice: $\lambda=\frac45$, $\mu=\frac12$ and
\[
 P=\frac1{10000}\begin{pmatrix}16946&3451&-992&2537\\3451&30184&856&-108\\-992&856&2733&-344\\2537&-108&-344&879\end{pmatrix}.
\]
Its leading principal minors are
\[
 \frac{8473}{5000},\qquad \frac{499588663}{10^8},\qquad \frac{1317395036843}{10^{12}}\qquad\text{and}\qquad \frac{125044355055249}{2\cdot10^{15}},
\]
all positive, so $P$ is positive definite. The matrix $K$ is then an explicit rational matrix, and $C_P(\theta)$ is the following linear combination with rational coefficients of the nine numbers $A_e$, $\re Z_e$, $\im Z_e$, $L_e$, $\re L_z$, $\im L_z$, $M_e$, $\re M_z$, $\im M_z$: \[ \begin{aligned} C_P(\theta)={}&\tfrac{130963453301025393}{55575268913444000}A_e-\tfrac{183920349380321459}{277876344567220000}\re Z_e+\tfrac{95947301639073811}{277876344567220000}\im Z_e\\ &-\tfrac{917139083085913}{8336290337016600}L_e-\tfrac{6145773526217781}{69469086141805000}\re L_z+\tfrac{282896396731486619}{833629033701660000}\im L_z\\ &+\tfrac{225798938136139847}{1250443550552490000}M_e+\tfrac{3679103289741521}{39696620652460000}\re M_z-\tfrac{10747725795500707}{312610887638122500}\im M_z. \end{aligned} \]

\subsection{The corrected function}
For $\theta\in(0,\pi]$ and a complex symmetric $2\times2$ matrix $M$ define
\[
 F(M)=\Qrel(M)+\tfrac45\,iU(M)-\tfrac12R(M)-C_P(\theta).
\]

\begin{proposition}\label{prop:support}
For every $\theta\in(0,\pi]$:
\begin{enumerate}
\item $F$ is holomorphic on a neighbourhood of $\mathcal B$, and $F(\overline M)=\overline{F(M)}$;
\item for every $f\in\cS$, $\re F(O_2)\le\re Q_f(z_\theta,\overline{z_\theta})$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part (i) is Lemma~\ref{lem:branches} together with Lemma~\ref{lem:half} for $\Qrel$; $C_P(\theta)$ is a real constant. For (ii), $F(O_2)=Q_f(z_\theta,\overline{z_\theta})+\bigl(\tfrac45iU(O_2)-\tfrac12R(O_2)\bigr)-C_P(\theta)$ by Proposition~\ref{prop:qrel}, and the real part of the middle term is at most $C_P(\theta)$ by Lemma~\ref{lem:cap}.
\end{proof}

So $\re F>0$ on $\mathcal B$ implies $\re Q_f(z_\theta,\overline{z_\theta})>0$ for every $f\in\cS$, and by Corollary~\ref{cor:chart} it is enough to check it on the three-dimensional half chart. Lemma~\ref{lem:cap} uses the Grunsky inequality for the even block, which the relaxation of Section~\ref{sec:grunskyq} ignores.

\subsection{The verified inequalities}
For $\theta\in[50.3^\circ,135^\circ]$ and $(\alpha,\psi,\omega)\in\mathcal X=[0,\frac\pi2]\times[-\frac\pi2,\frac\pi2]\times[-\pi,\pi]$, let
\[
 \Phi_F(\theta,\alpha,\psi,\omega)=\re F\bigl(M(\alpha,\psi,\omega)\bigr),\qquad \Phi_{\mathrm{rel}}(\theta,\alpha,\psi,\omega)=\re\Qrel\bigl(M(\alpha,\psi,\omega)\bigr),
\]
where $F$ and $\Qrel$ are taken at the angle $\theta$. Both are explicit elementary functions of four real variables: they involve $\exp$, $\cos$, $\sin$, $\tan$, $\artanh$, $\log$, $\arctan$ and the principal logarithm, and the entries of the rational matrix $K$.

\begin{lemma}\label{lem:verified}
\begin{enumerate}
\item $\Phi_F>0$ on $[50.3^\circ,90^\circ]\times\mathcal X$.
\item $\Phi_{\mathrm{rel}}>0$ on $[90^\circ,135^\circ]\times\mathcal X$.
\end{enumerate}
\end{lemma}

The proof of Lemma~\ref{lem:verified} is the exhaustive verification described next. Each part is split into closed bands of $\theta$ (Table~\ref{tab:trees}), and each band $I$ gives a box $I\times\mathcal X$ in $\R^4$, enlarged outward to machine-representable endpoints. A box is accepted if a rigorous lower bound for the function on it is strictly positive; otherwise it is bisected. Three lower bounds are used, and any one of them suffices: the interval extension of the function on the box, the second-order Taylor form and a variant of it. The Taylor form says that, for every point $\mathbf x$ of the box,
\[
 \Phi(\mathbf x)\ge\Phi(\mathbf x_0)-\sum_i|\partial_i\Phi(\mathbf x_0)|\,r_i-\frac12\sum_{i,j}\sup_{\mathrm{box}}|\partial_i\partial_j\Phi|\,r_ir_j ,
\]
where $\mathbf x_0$ is the centre of the box, $r_i$ its half-widths, and the suprema are enclosures over the whole box; in the verification $\Phi(\mathbf x_0)$ is replaced by a rigorous lower bound and $|\partial_i\Phi(\mathbf x_0)|$ by a rigorous upper bound, both computed at $\mathbf x_0$. (The variant keeps the sign of the diagonal second derivatives: $+\frac12\sum_i\min(0,\inf_{\mathrm{box}}\partial_i^2\Phi)\,r_i^2-\sum_{j<i}\sup_{\mathrm{box}}|\partial_i\partial_j\Phi|\,r_ir_j$ in place of the last sum; like the second-order form above, it follows from the integral form of Taylor's theorem.)

The verification uses the ball arithmetic library Arb \cite{Joh17} at 128 bits of precision. For each band the subdivision of the box into leaves is stored as data in \cite{Repo}; the verification checks that the leaves partition the box exactly and that the box contains $I\times\mathcal X$, and computes a lower bound on every leaf, bisecting further where needed. A band is accepted only when every leaf and every needed sub-leaf has a strictly positive lower bound.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llr@{}}
\toprule
band of $\theta$ & function & boxes checked\\
\midrule
$[50.3^\circ,55^\circ]$ & $\Phi_F$ & 36{,}762\\
$[55^\circ,60^\circ]$ & $\Phi_F$ & 42{,}121\\
$[60^\circ,70^\circ]$ & $\Phi_F$ & 43{,}457\\
$[70^\circ,80^\circ]$ & $\Phi_F$ & 63{,}128\\
$[80^\circ,90^\circ]$ & $\Phi_F$ & 63{,}302\\
$[90^\circ,95^\circ]$ & $\Phi_{\mathrm{rel}}$ & 8{,}986\\
$[95^\circ,100^\circ]$ & $\Phi_{\mathrm{rel}}$ & 8{,}128\\
$[100^\circ,105^\circ]$ & $\Phi_{\mathrm{rel}}$ & 7{,}562\\
$[105^\circ,115^\circ]$ & $\Phi_{\mathrm{rel}}$ & 13{,}517\\
$[115^\circ,125^\circ]$ & $\Phi_{\mathrm{rel}}$ & 12{,}519\\
$[125^\circ,135^\circ]$ & $\Phi_{\mathrm{rel}}$ & 12{,}024\\
\midrule
total & & 311{,}506\\
\bottomrule
\end{tabular}
\caption{The eleven bands of Lemma~\ref{lem:verified} and the number of boxes checked in each.}\label{tab:trees}
\end{table}

\iflong{} Appendix~\ref{app:trees} writes $\Phi_F$ and $\Phi_{\mathrm{rel}}$ explicitly in $\theta,\alpha,\psi,\omega$ and describes the check.\fi

\begin{proof}[Proof of Proposition~\ref{prop:middle}]
Let $f\in\cS$. For $\theta\in[90^\circ,135^\circ]$, Lemma~\ref{lem:verified}(ii) and Corollary~\ref{cor:chart}, applied to the entire function $\Phi=\Qrel$, give $\re\Qrel>0$ on $\mathcal B$, so $\re Q_f(z_\theta,\overline{z_\theta})=\re\Qrel(O_2)>0$ by Proposition~\ref{prop:qrel}. For $\theta\in[50.3^\circ,90^\circ]$, Lemma~\ref{lem:verified}(i) and Corollary~\ref{cor:chart}, applied to $\Phi=F$ (by Proposition~\ref{prop:support}(i)), give $\re F>0$ on $\mathcal B$, so $\re Q_f(z_\theta,\overline{z_\theta})\ge\re F(O_2)>0$ by Proposition~\ref{prop:support}(ii).
\end{proof}

\section{Proof of the main theorems}\label{sec:proof}

The three ranges of angles overlap. All their endpoints, measured in degrees, are rational, except $\theta_0=2\arcsin\frac{17}{40}$, the end of the range of Proposition~\ref{prop:near}.

\begin{lemma}\label{lem:connector}
$\theta_0>50.3^\circ$, that is, $\sin\bigl(\frac{503\pi}{3600}\bigr)<\frac{17}{40}$.
\end{lemma}

\begin{proof}
Since $\pi<\frac{355}{113}$ and the sine increases on $[0,\frac\pi2]$, we have $\sin\frac{503\pi}{3600}<\sin x$ with $x=\frac{503}{3600}\cdot\frac{355}{113}=\frac{35713}{81360}$. For $0<x<1$ the Taylor series of $\sin x$ alternates with decreasing terms, so
\[
 \sin x\le x-\frac{x^3}6+\frac{x^5}{120}<\frac{424991}{10^6}<\frac{17}{40}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:circle}]
Let $f\in\cS$ and $\theta\in(0,\pi]$. If $\theta\le\theta_0$, then $\re Q_f(z_\theta,\overline{z_\theta})\ge\sin^2(\theta/2)/80>0$ by Proposition~\ref{prop:near}. If $50.3^\circ\le\theta\le135^\circ$, then $\re Q_f(z_\theta,\overline{z_\theta})>0$ by Proposition~\ref{prop:middle}. If $135^\circ\le\theta\le180^\circ$, then $\re Q_f(z_\theta,\overline{z_\theta})>\frac1{2000}$ by Proposition~\ref{prop:far}. By Lemma~\ref{lem:connector} these three ranges cover $(0^\circ,180^\circ]$. Proposition~\ref{prop:reduction} now gives both theorems, and Proposition~\ref{prop:sharp} shows that the radius $\frac12$ cannot be enlarged.
\end{proof}

\begin{remark}\label{rem:quantitative}
The proof gives more than $Q_f\ne0$. For distinct $z,w$ with $|z|=|w|=r\le\frac12$ and angular distance $\theta$, it gives $\re Q_f(z,w)\ge\sin^2(\theta/2)/80$ when $\theta\le\theta_0$, and $\re Q_f(z,w)>\frac1{2000}$ when $\theta\ge135^\circ$. On the middle range the bound is $\re Q_f>0$ (Proposition~\ref{prop:middle}). Figure~\ref{fig:bounds} compares these bounds with the values for a rotation of the Koebe function.\iflong{} Appendix~\ref{app:misc} shows that the constant $\frac1{80}$ cannot be replaced by any number larger than $\frac4{27}$.\fi
\end{remark}\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/fig_bounds.pdf}
\caption{The bounds of Remark~\ref{rem:quantitative} for $\re Q_f(z_\theta,\overline{z_\theta})$, $f\in\cS$ (thick lines; the shaded background marks the middle range $50.3^\circ\le\theta\le135^\circ$, where positivity is proved without an explicit bound), and the value $\re Q_{k_\pi}(z_\theta,\overline{z_\theta})$ for the rotation $k_\pi(z)=-k(-z)$ of the Koebe function (thin line). The vertical scale is logarithmic.}\label{fig:bounds}
\end{figure}

\section*{Data and code availability}
The programs of Sections~\ref{sec:near}, \ref{sec:far} and~\ref{sec:middle}, their input data and their outputs are in the repository \cite{Repo}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}